\documentclass[aop,preprint]{imsart}
\RequirePackage{amsthm,amsmath,mathtools,amsfonts,amssymb}
\RequirePackage[numbers]{natbib}
\input{ising_dual_figures}
\RequirePackage[hidelinks]{hyperref}

\startlocaldefs
\setpkgattr{figurename}{size}{\upshape\scshape}
\newcommand{\E}{\mathbb E}
\newcommand{\En}{\mathcal E}
\newcommand{\B}{\mathsf B}
\newcommand{\rsigma}{\boldsymbol{\sigma}}
\newcommand{\one}{\mathbf 1}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\sq}[1]{\|#1\|_2^2}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Ent}{Ent}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\endlocaldefs

\begin{document}

\begin{frontmatter}
\pdfsubject{Research preprint on critical Ising dynamics}
\title{Relaxation Beyond the Diffusive Scale for the Critical
Two-Dimensional Ising Model}
\runtitle{Critical Ising dynamics}
\runauthor{Y. Yoshida}

\begin{aug}
\author[A]{\fnms{Yuichi}~\snm{Yoshida}\ead[label=e1]{yyoshida@nii.ac.jp}}
\address[A]{National Institute of Informatics\printead[presep={,\ }]{e1}}
\end{aug}

\begin{abstract}
We consider continuous-time heat-bath Glauber dynamics for the critical
nearest-neighbor Ising model on the two-dimensional torus of side
length $L$, at zero field and with each site updated at rate one.
We prove that the integrated autocorrelation time of the total
magnetization is at least $cL^{2+\delta}$ for some $c,\delta>0$.
The relaxation time therefore exceeds the diffusive scale $L^2$ by a power
of $L$. In particular, the dynamical critical exponent $z$, if it
exists, satisfies $z>2$.
\end{abstract}


\end{frontmatter}

\section{Introduction}

In the critical Ising model on the two-dimensional torus of side
length $L$, spins separated by a distance of order $L$ have correlation
of order $L^{-1/4}$ \cite[Theorem~13]{BI}. How long does the \emph{total
magnetization}, the sum of all spins, retain memory of its initial value
under local spin updates? In particular, can the relaxation
time grow as $L^2$ up to logarithmic corrections? We show that it
exceeds $L^2$ by a power of $L$ and that this slowdown is already
visible in the equilibrium autocorrelation of the total magnetization.

\subsection{Background and previous work}

We consider the ferromagnetic nearest-neighbor Ising model on the square torus
$\mathbb T_L \coloneqq (\mathbb Z/L\mathbb Z)^2$ at zero field and inverse
temperature $\beta_c \coloneqq\nobreak \frac12\log(1+\sqrt2)$. A \emph{spin configuration}
is an assignment $\sigma\in\Omega$, where $\Omega \coloneqq \{-1,+1\}^{\mathbb T_L}$ and
$\sigma_x$ denotes the \emph{spin} at site $x$. For $S\subseteq\mathbb T_L$,
let $\Omega_S \coloneqq \{-1,+1\}^S$ and write $\sigma_S\in\Omega_S$ for the restriction of $\sigma$
to $S$. We use boldface for a random configuration $\rsigma$,
its spins $\rsigma_x$ and its restrictions $\rsigma_S$, and plain
type for their realizations. Let $\pi$ be the Gibbs measure on $\Omega$.
For $f\colon\Omega\to\mathbb R$ we abbreviate $f(\rsigma)$ to $f$
in expectations, as in $\E_\pi f \coloneqq \E_{\rsigma\sim\pi}[f(\rsigma)]$.

In \emph{continuous-time heat-bath Glauber dynamics}, each
site has an independent rate-one Poisson clock. When it rings, the
spin at that site is resampled from its conditional distribution given
the other spins. Write $\tau_{\rm rel}(L)$ for the \emph{relaxation time},
the inverse spectral gap of this dynamics. The \emph{dynamical critical
exponent} $z$, when it exists, is defined by
\[
 \tau_{\rm rel}(L)=L^{z+o(1)} .
\]

\subsubsection*{Power laws and logarithmic corrections}
The magnetization is a scalar quantity that measures the alignment
of the spins. In the terminology of statistical physics, it is the
\emph{order parameter} of the Ising model. Since a single-site update can
change the total magnetization, this order parameter is not conserved.
The corresponding dynamics belongs to \emph{Model~A} in the classification
of Hohenberg and Halperin \cite{HH}.
Using a perturbative calculation in Model~A, Adzhemyan et al.\ \cite{Adz}
estimated the dynamical critical exponent $z$ of the two-dimensional
Ising model to be approximately $2.14$. On the lattice, Nightingale and
Bl\"ote \cite[arXiv version, Table~I]{NB} obtained a numerical estimate
near $2.17$ for the slowest relaxation mode. They used random single-site
heat-bath updates and measured time in units of $L^2$ updates.

On finite lattices a logarithmic correction can mimic an exponent
above two. For instance, doubling $L$ multiplies $L^2\log L$ by
$4(1+\log 2/\log L)$, which approaches four only logarithmically.
Following a suggestion of Domany \cite{Domany}, Nightingale and
Bl\"ote \cite[Eq.~(49) and Table~II]{NB} tested a leading term
proportional to $L^2(1+b\log L)$, with $b$ a real coefficient,
alongside a power law with a free exponent. They found that a
power law with $z\approx 2.17$ generally
fit their data better than $L^2$ with a logarithmic correction.
Arjunwadkar et al.\ \cite{AFKS} reanalyzed the data and found that
the evidence for logarithmic corrections depends on whether the
finite-size expansion allows odd powers of $1/L$.

Liu et al.\ \cite{Liu} studied the equilibrium autocorrelation of the
magnetization using random single-spin Metropolis updates. In two
dimensions, they observed a crossover from stretched-exponential to
exponential decay. Their data for different lattice sizes were consistent
with a crossover time of order $L^{2.17}$, where the exponent was taken
from earlier work. Here we study the integral
of the normalized autocorrelation over all times.

\subsubsection*{Rigorous bounds}
An argument of Halperin \cite{Halperin} bounds the integrated
autocorrelation time of the magnetization from below in terms of
the \emph{magnetic susceptibility}. On our torus the susceptibility is
proportional to the sum of the correlations of a given spin with
all spins, which grows as $L^{7/4}$
(Section~\ref{sec:comparison}). Lubetzky and Sly
\cite[arXiv version, Theorems 4.1 and 4.2]{LS} proved polynomial bounds on both
sides at criticality. For some constants $c,C>0$ they obtained
\[
 cL^{7/4}\le\tau_{\rm rel}(L)\le L^C .
\]
For the lower bound they use the magnetization in a central square
as a test function. For the upper bound they compare the dynamics in
boxes of different sizes.

A different route to a lower bound comes from the relation between
stochastic dynamics and quantum spin systems. Isakov et al.\
\cite{Isakov} gave a physical argument suggesting $z\ge2$ for a
class of quantum critical points that includes the one corresponding
to Ising dynamics. Masaoka, Soejima and Watanabe \cite{MSWff}
proved such a bound for a class of frustration-free Hamiltonians with
power-law correlations.

To see the connection, let $L^2(\pi)$ be the space of real-valued
functions on $\Omega$ with inner product $\ip f g \coloneqq \E_\pi[fg]$
and norm $\|f\|_2 \coloneqq \sqrt{\ip f f}$. We identify a function
$g\colon\Omega_S\to\mathbb R$ with the function $\sigma\mapsto g(\sigma_S)$
on $\Omega$. The negative heat-bath generator on $L^2(\pi)$ is
$H_{\rm site} \coloneqq\nobreak \sum_{x\in\mathbb T_L}H_x$, where for $f\in L^2(\pi)$,
\[
 H_x f \coloneqq f-\E_\pi[f\mid\rsigma_{\mathbb T_L\setminus\{x\}}].
\]
Each $H_x$ is an orthogonal projection, so its energy
$\ip f{H_x f}=\sq{H_x f}$ is nonnegative. The constant function
$\one(\sigma) \coloneqq 1$ simultaneously minimizes all these energies, since
$H_x\one=0$ for every $x$. This is the \emph{frustration-free property}.

For the critical Ising model on $d$-dimensional tori of odd side
length, Masaoka, Soejima and Watanabe \cite[Theorem 1]{MSW} obtained
a lower bound of $c_d L^2/(\log L)^2$ on the relaxation time for
every $d\ge2$. The scale $L^2$ can be seen directly in their proof.
In two dimensions they sum the correlations of the spin at the origin
with spins on the boundary of the square $[-(L-1)/2,(L-1)/2]^2$
representing the torus. They bound this sum below by a positive
constant using the Simon--Lieb inequality and above in terms of the
spectral gap using a correlation estimate of Gosset and Huang
\cite{GH}. Since the square has $O(L)$ boundary sites and
$\tau_{\rm rel}(L)\ge1$ for large $L$, the two bounds
\cite[Eqs.~(24) and (34)]{MSW} give
\[
 1\le C L\exp\!\left(-\frac{cL}{\sqrt{\tau_{\rm rel}(L)}}\right)
\]
for large odd $L$.
Taking logarithms gives $L/\sqrt{\tau_{\rm rel}(L)}=O(\log L)$.
This allows both an exponent strictly above two and a relaxation
time of order $L^2$ with logarithmic corrections.

\subsection{Main result}

In two dimensions we rule out $\tau_{\rm rel}(L)=L^{2+o(1)}$ for
both even and odd side lengths. Our bound holds without assuming
the existence of the dynamical critical exponent.
Let $\rsigma(t)\in\Omega$ be the configuration at time $t\ge0$,
with $\rsigma(0)$ drawn from $\pi$.
For observables of the dynamics, $\E_\pi$ also averages over the
randomness of the updates.
The \emph{rescaled magnetization} is the function $M\colon\Omega\to\mathbb R$
given by $M(\sigma) \coloneqq L^{-15/8}\sum_{x\in\mathbb T_L}\sigma_x$. Define its
\emph{integrated autocorrelation time} by
\[
 \tau_M(L) \coloneqq \int_0^\infty
 \frac{\E_\pi[M(\rsigma(0))M(\rsigma(t))]}{\E_\pi[M^2]}\,dt .
\]
Thus $\tau_M(L)$ measures how long the magnetization retains memory
of its initial value in equilibrium.
Spin-flip symmetry gives $\E_\pi M=0$. The normalization of $M$
cancels in the ratio. In Section~\ref{sec:susceptibility} we will
show that with this normalization $\E_\pi[M^2]\asymp1$.

\begin{theorem}\label{thm}
There are constants $c,\delta>0$ such that, for all sufficiently large $L$,
\[
 \tau_{\rm rel}(L)\ \ge\ \tau_M(L)\ \ge\ cL^{2+\delta}.
\]
In particular,
$\liminf_{L\to\infty}\log\tau_{\rm rel}(L)/\log L>2$.
\end{theorem}

Recall that $-H_{\rm site}$ is the generator of the dynamics, so the
transition operator at time $t$ is $e^{-tH_{\rm site}}$.
By reversibility and spectral decomposition,
\[
 \tau_M(L)=\int_0^\infty
 \frac{\ip M{e^{-tH_{\rm site}}M}}{\sq M}\,dt
 =\frac{\ip M{H_{\rm site}^{-1}M}}{\sq M},
\]
where the inverse acts on the subspace of \emph{centered functions},
those $f\in L^2(\pi)$ with $\E_\pi f=0$. Thus $\tau_M(L)$ is a
weighted average of the reciprocals of the positive eigenvalues
of $H_{\rm site}$. The weight
of each eigenspace is the squared norm of the projection of $M/\|M\|_2$
onto it. The largest reciprocal is $\tau_{\rm rel}(L)$, which proves
the first inequality of Theorem~\ref{thm}. A lower bound on the
maximum alone does not imply a comparable lower bound on the weighted
average.

\subsection{Idea of the proof}
Applying Cauchy--Schwarz to the spectral representation of $\tau_M(L)$
gives Halperin's susceptibility bound \cite{Halperin}
(see also \cite[Eq.~(A7)]{MSW}),
\[
 \tau_M(L)\ge\frac{\sq M}{\ip M{H_{\rm site}M}}\asymp L^{7/4}.
\]
To go beyond $L^2$, we ask how much longer the magnetization retains
memory when we reduce the radius of a block update by a factor $B>1$.
Even a constant gain over the diffusive factor $B^2$ at each scale
gives an extra power of $L$.

\subsubsection*{Comparing successive scales}
Following Martinelli \cite{Martinelli}, Lubetzky and Sly
\cite[Section~3]{LS} used block dynamics to relate the spectral gap
in a box to gaps in smaller boxes. We keep the torus and the observable
fixed and vary the update radius. We cover the torus by overlapping
squares of $\ell_\infty$-radius $s$ and resample each square at rate
one given the exterior spins. We use integer radii and choose the
centers so that each site belongs to a bounded number of squares,
uniformly in $s$ and $L$.
Write $-H_s$ for the generator on $L^2(\pi)$ and
$T_s \coloneqq \ip M{H_s^{-1}M}$ for the integrated autocovariance of $M$,
with the inverse taken on centered functions.

Our main task is to prove that for some integers $B>1$ and $A_0\ge100$,
\begin{equation}\label{gain}
 T_r\ge 2B^2 T_{Br}\qquad (r\ge100,\ Br\le L/A_0).
\end{equation}
Assume \eqref{gain} for now. For large $L$, take the largest integer
$k$ with $s \coloneqq 100B^k\le L/A_0$. The susceptibility bound
$T_s\gtrsim(L/s)^{7/4}$ from Section~\ref{sec:susceptibility}
gives $T_s\gtrsim1$.
Iterating \eqref{gain} down to radius $100$ takes $k=\log_B L+O(1)$
steps. The factors $B^2$ give the diffusive scale $L^2$ and the
factors $2$ supply the extra power $L^{\log_B2}$. Passing to single
sites costs only a constant factor since the final blocks have bounded size
(Section~\ref{sec:comparison}).

\subsubsection*{The gain over diffusion}
We now outline the proof of \eqref{gain}. For a function $h\in L^2(\pi)$, write
$\En_s(h) \coloneqq\nobreak \ip h{H_s h}$ for its \emph{Dirichlet energy} at scale $s$.
Cauchy--Schwarz gives
\[
 \ip M h^2\le T_s\En_s(h),\qquad
 \text{with equality for }h=H_s^{-1}M.
\]
Taking $h=M$ gives the susceptibility bound. To compare the fine
scale $r$ with the coarse scale $R \coloneqq Br$, we start with the optimal
test function $u \coloneqq H_R^{-1}M$ at scale $R$. We seek an approximation
$F\in L^2(\pi)$ with small $\En_r(F)$ and $\ip M F$ close to
$\ip M u=T_R$. In Section~\ref{sec:grid} we will construct $F$ satisfying
\[
 \|F-u\|_2\le C\sqrt{T_R},\qquad \En_r(F)\le C B^{-2}T_R
\]
for an absolute constant $C$. The first bound implies
$\ip M F\ge T_R/2$ for large $A_0$, since $\|M\|_2\asymp1$
and $T_R\gtrsim A_0^{7/4}$.
Taking $s=r$ and $h=F$ gives $T_r\ge B^2T_R/(4C)$. The factor $1/(4C)$
could be less than one, and a loss at every step would cost a power of $L$.

Where does Cauchy--Schwarz lose information? For a block
$U\subseteq\mathbb T_L$, the \emph{block gradient}
$D_U h \coloneqq h-\E_\pi[h\mid\rsigma_{U^c}]$ measures how $h$ varies when
only the spins in $U$ change. Let $\Lambda_r\subseteq\mathbb T_L$ be
the set of centers of the fine blocks of radius $r$. For $i\in\Lambda_r$,
write $U_i$ for the block centered at $i$ and $D_i \coloneqq D_{U_i}$ for its
gradient. Let $f \coloneqq H_r^{-1}M$ be the optimal test function at scale $r$.
Since $H_r=\sum_i D_i$ and each $D_i$ is
an orthogonal projection,
\[
 \ip M F=\sum_i\ip{D_i f}{D_i F},\qquad
 \En_r(h)=\sum_i\sq{D_i h}.
\]
Bounding the first sum by $\sqrt{\En_r(f)\En_r(F)}$ ignores whether
the two gradients are large on the same configurations.

We will choose rare events $A_i\subseteq\Omega$, one per block,
that carry nearly all of $\En_r(f)=T_r$ but contribute little to
$\En_r(F)$ on the scale $B^{-2}T_R$. For any small $\eta>0$ and
sufficiently large $B$, we aim to prove
\[
 \sum_i\int_{A_i^c}|D_i f|^2\,d\pi\le\eta T_r,\qquad
 \sum_i\int_{A_i}|D_i F|^2\,d\pi\le\eta B^{-2}T_R .
\]
Given these estimates, split each inner product over $A_i$ and
$A_i^c$. Cauchy--Schwarz then gains a factor $\sqrt\eta$ from
$F$ on $A_i$ and from $f$ on $A_i^c$. Thus
\[
 T_R/2\le\ip M F\le(1+\sqrt C)\sqrt\eta\,B^{-1}\sqrt{T_rT_R},
\]
which gives \eqref{gain} for small enough $\eta$.

\subsubsection*{Why the energy of \texorpdfstring{$f$}{f} concentrates}
If a nonnegative random variable has mean much smaller than its root
mean square, rare large values account for most of its second moment.
For each block, the nonnegative random variable is the local oscillation
of a smoothed approximation to $f$. We average this oscillation with
the distant spins held fixed. We will show that the squared $L^2$ norms
of these averages sum to much less than $T_r$.

We smooth $f$ locally to control the mean oscillation while changing
the block gradients only slightly.
For each block $U_i$, choose a larger square with the same center.
In Section~\ref{sec:fine} we apply a fixed number of random updates to
$f$, using nearby blocks whose union contains this square. Let
$g_i\in L^2(\pi)$ be the average of the resulting functions over
update sequences, conditional on visiting each of these blocks at
least once. We will show that \mbox{$\sum_i\sq{D_i(f-g_i)}\le\eta T_r/4$}.
Let $b_i$ be the maximum minus the minimum of $g_i$ as the spins in
the square vary. This oscillation bounds $|D_i g_i|$ and depends
only on spins outside the square.

Let $l_i$ be the conditional mean of $b_i$ given the spins outside
a much larger square about $i$ containing the entire update region.
For $K>0$, let $A_i \coloneqq \{b_i>K l_i\}$. Given these exterior
spins, Markov's inequality bounds the probability of $A_i$ by $1/K$.
On $A_i^c$ we have $|D_i g_i|\le b_i\le K l_i$.
Writing \mbox{$D_i f=D_i(f-g_i)+D_i g_i$} gives
\[
 \sum_i\int_{A_i^c}|D_i f|^2\,d\pi
 \le 2\sum_i\sq{D_i(f-g_i)}+2K^2\sum_i\sq{l_i}.
\]
The smoothing estimate bounds the first term by $\eta T_r/2$.
To bound the second term by $\eta T_r/2$, we need
$\sum_i\sq{l_i}\le\eta T_r/(4K^2)$.

Section~\ref{sec:means} proves this bound for fixed $K$ and sufficiently
large outer squares. Since $M$ is increasing and heat-bath updates
preserve monotonicity, $f=\int_0^\infty e^{-tH_r}M\,dt$ and each $g_i$
are increasing. Thus $b_i$ is the increase in $g_i$ when the spins
in the inner square change from all minus to all plus.
To estimate $\sq{l_i}=\E_\pi[l_i b_i]$, we fix the spins outside
the update region, which also fixes $l_i$. Positive association and
smoothing bound the conditional mean of $b_i$ by a constant times
the conditional covariance of $f$ with a bounded local function.
We then use $H_r f=M$ and decay of correlations among these local
functions to control the sum over $i$.

\subsubsection*{Approximating \texorpdfstring{$u$}{u} by observing narrow bands}
The rare events $A_i$ carry nearly all of $\En_r(f)$. For the second
gradient estimate we seek an approximation $F$ to $u$ for which
these events contribute at most $\eta B^{-2}T_R$ to $\En_r(F)$.

In Section~\ref{sec:grid} we will approximate $u$ by its conditional
mean given the spins in narrow parallel bands spaced a small fraction
of $R$ apart. The regions between bands are conditionally independent
and thin enough for the coarse energy $\En_R(u)=T_R$ to control the
mean squared error. Yet the spacing is large compared with $r$, so
most fine blocks miss the bands and the conditional mean has zero
gradient there.

For each choice of bands we smooth the conditional mean by applying
the heat-bath update at each fine block once. Averaging the resulting functions
over band positions and directions gives $F$. The two
factors of $1/B$ in $\En_r(F)\lesssim B^{-2}T_R$ come from bounding
first the average energy and then the energy of the average.

First, fix the spins on every other band and slide the rest through
$\asymp B$ positions several fine block radii apart. At each position,
consider the mean of $u$ given the spins on all bands. We predict
this mean by conditioning on the spins on the fixed bands and at the
next position of the moving bands. At the last position we use only
the fixed bands. These predictors use only spins outside the current
neighborhood of the moving bands, so their mean squared errors bound the cost of
resampling that neighborhood. Each position separates earlier ones
from later ones. The resulting Markov property makes the prediction
errors orthogonal, and we show that their mean squares sum to $O(T_R)$
after averaging over the fixed spins. Averaging over positions gives
$O(T_R/B)$, which the sweep of fine updates transfers to the average
fine energy without counting the neighborhood once per block.

Second, even after smoothing, a given block can have a nonzero
gradient only if a band passes within distance $O(r)$, an event of
probability $O(r/R)=O(1/B)$. By Cauchy--Schwarz, squaring the average
gradient thus gains another factor of $1/B$.

Why vary the directions? Recall that we want the rare events $A_i$
to contribute little to the energy of $F$. Since $D_i F$ is an average
over choices of bands, its square is the average of the product of
two gradients obtained from independent choices of bands on the same
spin configuration. Only pairs in which both choices place a band
near $i$ contribute. Among these pairs, nearly parallel bands are rare.

For the remaining pairs, we fix the spins near $i$, where the bands
may overlap, as well as those far from $i$. In the intervening annulus,
the two gradients depend on well-separated sets of spins. As we
show in Section~\ref{sec:fine}, the events $A_i$ remain rare
under this conditioning. The $L^p$ estimate of Section~\ref{sec:static}
with $p<2$ then gives a gain proportional to a positive power of the
conditional probability of $A_i$. Together with the small probability
of nearly parallel bands, this yields the desired factor $\eta$.

\section{Comparison of block dynamics}\label{sec:comparison}
We now specify the blocks and reduce Theorem~\ref{thm} to two estimates
on the distribution of Dirichlet energy. For $U\subseteq\mathbb T_L$,
the heat-bath update acts on $h\in L^2(\pi)$ by
$(P_U h)(\sigma) \coloneqq \E_\pi[h(\rsigma)\mid\rsigma_{U^c}=\sigma_{U^c}]$.
The block gradient is $D_U h=h-P_U h$.
Both $P_U$ and $D_U$ are orthogonal projections on $L^2(\pi)$.
Thus $H_{\rm site}=\sum_x D_{\{x\}}$ and
$\sq{D_U h}$ is the expected conditional variance of $h$ given the
exterior of $U$. We use two properties of these projections.
If $A\subseteq U$ then $P_AP_U=P_UP_A=P_U$, so that
$\sq{D_A h}\le\sq{D_U h}$. If $U,V\subseteq\mathbb T_L$ are disjoint and nonadjacent,
then $P_UP_V=P_VP_U=P_{U\cup V}$ by conditional independence given
the exterior of $U\cup V$.

\subsection{Blocks and the susceptibility bound}\label{sec:susceptibility}
Use the periodic maximum distance $\dist$ on the torus.
For $i\in\mathbb T_L$ and $s\ge0$, write $\B(i,s)$ for the set of
sites within distance $s$ of $i$. For two sets we take the minimum
distance between their points.
For integers $100\le s\le L/100$, let $N_s$ be the nearest even
integer to $L/(1.1s)$, breaking ties upwards. On each axis round
$kL/N_s$, $0\le k<N_s$, to the nearest lattice point, and take the
product grid $\Lambda_s\subseteq\mathbb T_L$. The gaps lie in $[1.05s,1.15s]$, since
$|N_s-L/(1.1s)|\le1$ and rounding the endpoints changes a gap by at
most one. Since $N_s$ is even, we can color the blocks by the parities
of their grid indices in Section~\ref{sec:grid}.

Each square $\B(i,s)$ with $i\in\Lambda_s$ resamples at rate one.
All sites lie within $0.575s$ of a center, so the dynamics is
irreducible. Write $-H_s$ for its generator and
$\En_s\colon L^2(\pi)\to[0,\infty)$ for the Dirichlet energy. Then
\[
 H_s \coloneqq \sum_{i\in\Lambda_s}D_{\B(i,s)},\qquad
 \En_s(h)=\ip h{H_s h},\qquad T_s=\ip M{H_s^{-1}M}.
\]
Throughout, implicit constants are absolute unless a dependence is
indicated. At the coarse radius $s=R$, we will use the next estimates
to bound $|\ip M{F-u}|$ by $T_R/2$. At the largest radius they give
$T_s\gtrsim1$ to start the iteration.

\begin{lemma}[Magnetization and block energy]\label{lem:static}
For every integer $100\le s\le L/100$, the normalized magnetization
$M$ satisfies
\begin{equation}\label{static}
 \sq M\asymp1,\qquad \En_s(M)\lesssim(s/L)^{7/4},\qquad
 T_s\gtrsim (L/s)^{7/4}.
\end{equation}
\end{lemma}
\begin{proof}
To compare spin correlations on a square and on the torus, we use the
\emph{Fortuin--Kasteleyn (FK) representation} \cite[Section~2.4]{LS}.
Given the spins, the \emph{Edwards--Sokal coupling} opens each edge
joining equal spins independently with probability $1-e^{-2\beta_c}$
and closes the rest. Given the edges, each cluster receives an independent
uniform spin in $\{-1,1\}$. Thus the \emph{two-point function} on the torus is
\[
 \E_\pi[\rsigma_x\rsigma_y]=\Pr\nolimits_{\rm FK}(x\leftrightarrow y),
\]
where $x\leftrightarrow y$ means that $x$ and $y$ lie in the same cluster of open edges.

Conditioning on the edges outside a square identifies boundary vertices
connected by open paths outside.
Connection probabilities increase with these identifications, from
\emph{free} (none) to \emph{wired} (all boundary vertices identified).
The free FK law gives free Ising boundary conditions. Under the wired
law, fixing the boundary spin to $+1$ gives \emph{plus} boundary conditions
\cite[arXiv version, pp.~7--8]{CJN}. The identity still holds, counting
connections through the wired boundary, since at least one of any two
distinct clusters has an independent uniform spin.

We claim that for $x,y\in\mathbb T_L$,
\[
 \E_\pi[\rsigma_x\rsigma_y]\asymp (1+\dist(x,y))^{-1/4}.
\]
For large $d \coloneqq \dist(x,y)$, choose representatives of $x,y$ in
$\mathbb Z^2$ at $\ell_\infty$-distance $d$ and center a square of
side approximately $3d/2$ at their midpoint.
The square embeds in the torus since $d\le L/2$. After rescaling to
unit side length the two points stay uniformly separated from each
other and from the boundary. The free and plus two-point functions
on this square bound the torus correlation from below and above,
respectively. Both are of order $d^{-1/4}$ by Chelkak, Hongler and
Izyurov \cite[Theorem 1.1]{spin}.
For bounded $d$, keep only a shortest lattice path from $x$ to $y$,
of length $k\le 2d$. Deleting edges can only decrease the correlation
by ferromagnetic monotonicity, and the endpoint correlation on the
path is $(\tanh\beta_c)^k$. The upper bound follows from
$\sigma_x\sigma_y\le1$ for every configuration $\sigma$.

There are $\asymp k$ sites at distance $k$ from $x$ for
$1\le k\le L/2$. Hence
$\sum_{y\in\B(x,s)}\E_\pi[\rsigma_x\rsigma_y]\asymp s^{7/4}$
for $1\le s\le L/2$. Taking $s=L/2$ and summing over $x$ gives
$\sq M\asymp L^{-15/4}L^2 L^{7/4}=1$. For single-site
updates, the conditional variance of each spin given the others is
bounded away from zero since each site has only four neighbors and
$\beta_c$ is fixed. Thus $\ip M{H_{\rm site}M}\asymp L^2(L^{-15/8})^2=L^{-7/4}$.

Given the spins outside $U \coloneqq \B(i,s)$, only the contribution to $M$
from $U$ can vary. By the law of total variance, the expected conditional
variance $\sq{D_U M}$ is at most the unconditional variance of this
contribution. Using $U\subseteq\B(x,2s)$ for each $x\in U$ and the
sum of correlations above, we obtain
\[
 \sq{D_U M}\le \Var_\pi\Big(L^{-15/8}\sum_{x\in U}\rsigma_x\Big)
 \lesssim L^{-15/4}s^2s^{7/4}=(s/L)^{15/4}.
\]
Summing over $O((L/s)^2)$ blocks gives the second estimate in
\eqref{static}. The third follows from $T_s\En_s(M)\ge\|M\|_2^4$.
\end{proof}

\subsection{Two estimates for the block gradients}
We now reduce \eqref{gain} to two estimates on the fine block
gradients, one on each event $A_i\subseteq\Omega$ and one on its
complement.
For integers $r\ge100$ and $B>1$ with $R=Br\le L/100$, recall the
centered functions $f,u\in L^2(\pi)$ defined by
\[
 f=H_r^{-1}M,\qquad u=H_R^{-1}M.
\]
For each center $i\in\Lambda_r$, let $U_i \coloneqq \B(i,r)$ be its fine
block. Recall that $D_i=D_{U_i}$ is its block gradient. For any $F\in L^2(\pi)$,
\[
 \ip f{H_r F}=\sum_{i\in\Lambda_r}\ip{D_i f}{D_i F},\qquad
 \sum_{i\in\Lambda_r}\sq{D_i f}=T_r.
\]
For an event $E\subseteq\Omega$, write $\one_E\colon\Omega\to\{0,1\}$
for its indicator. For $n>w>1$, let $\mathcal P_i(w,n)$ be the
$\sigma$-field generated by the spins on $\B(i,wr)$ and outside
$\B(i,nr)$. We require each $A_i$ to remain rare after revealing
these spins. The conditional probability
\[
 \pi(A_i\mid\mathcal P_i(w,n))=\pi(A_i\mid\rsigma_{\B(i,wr)},\rsigma_{\B(i,nr)^c})
\]
is a $[0,1]$-valued function of these spins. All bounds on it hold
almost surely for each $i\in\Lambda_r$.

Proposition~\ref{coarse} gives one approximation $F$ that works for
every admissible family of events. Proposition~\ref{fine} selects
the events using $f$. We will prove these propositions in
Sections~\ref{sec:grid} and~\ref{sec:fine}, respectively.

\begin{proposition}[Approximation by parallel bands]\label{coarse}
There is an absolute $C$ with the following property. Given $\eta>0$,
one can choose $w>1$ and $q>0$ so that for each integer $n>2w$
there is a threshold $B_0=B_0(n,\eta)$ for which the following
bounds hold. For all integers $B\ge B_0$,
$r\ge100$ and $L\ge100Br$, there exists $F\in L^2(\pi)$ such that
\[
 \|F-u\|_2\le C\sqrt{T_R},\qquad
 \En_r(F)\le C B^{-2}T_R,
\]
and for every family of events $(A_i)_{i\in\Lambda_r}$ satisfying
$\pi(A_i\mid\mathcal P_i(w,n))\le q$,
\[
 \sum_i\sq{\one_{A_i}D_i F}\le\eta B^{-2}T_R .
\]
\end{proposition}

\begin{proposition}[Concentration of Dirichlet energy on rare events]\label{fine}
For every $w>1$, $q>0$ and $\eta>0$ there is an integer
$n_0=n_0(w,q,\eta)>2w$ such that for all integers $n\ge n_0$,
$r\ge100$ and $L\ge100n^2r$, there exist events $(A_i)_{i\in\Lambda_r}$
satisfying
\[
 \pi(A_i\mid\mathcal P_i(w,n))\le q,\qquad
 \sum_i\sq{\one_{A_i^c}D_i f}\le\eta T_r.
\]
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm} from the propositions]
With $C$ from Proposition~\ref{coarse}, take $\eta>0$ so small that
$(1+\sqrt C)\sqrt\eta\le1/4$. Choose $w,q$ from Proposition~\ref{coarse},
then $n\ge n_0(w,q,\eta)$ from Proposition~\ref{fine}, and finally
$B\ge B_0(n,\eta)$ with $B>n^2$. By \eqref{static} we can fix
$A_0\ge100$ large enough that $C\|M\|_2\le\sqrt{T_R}/2$ whenever
$R\le L/A_0$. All these choices are independent of $r$ and $L$.

For any $r\ge100$ with $Br\le L/A_0$, we have
$L\ge100Br\ge100n^2r$. Take $F$ from Proposition~\ref{coarse} and
$(A_i)$ from Proposition~\ref{fine}. We have
$|\ip M{F-u}|\le C\|M\|_2\sqrt{T_R}\le T_R/2$.
We split each inner product $\ip{D_i f}{D_i F}$ over $A_i$ and $A_i^c$.
We put $\one_{A_i}$ on $D_i F$ to use the energy bound in
Proposition~\ref{coarse} and $\one_{A_i^c}$ on $D_i f$ to use the
bound in Proposition~\ref{fine}. Applying Cauchy--Schwarz separately
to the two sums gives
\begin{align*}
 \tfrac12 T_R
 &\le\ip M F=\sum_i\ip{D_i f}{D_i F}\\
 &\le\sqrt{T_r}\Big(\sum_i\sq{\one_{A_i}D_i F}\Big)^{1/2}
   +\Big(\sum_i\sq{\one_{A_i^c}D_i f}\Big)^{1/2}\sqrt{\En_r(F)}\\
 &\le (1+\sqrt C)\sqrt\eta\,B^{-1}\sqrt{T_r T_R}.
\end{align*}
Thus $T_r\ge4B^2T_R$, proving \eqref{gain}.

For $L\ge100A_0$, take the largest nonnegative integer $k$ with
$s \coloneqq 100B^k\le L/A_0$. Then $s>L/(BA_0)$ and $T_s\gtrsim1$ by
\eqref{static}. Iterating \eqref{gain} gives
\[
 T_{100}\ge(2B^2)^kT_s\gtrsim_{B,A_0} L^{2+\delta},
 \qquad \delta \coloneqq \log_B 2.
\]
Assign each site to a containing block of radius $100$. Each block
receives at most $201^2$ sites. Enlarging the singletons to their
assigned blocks gives $H_{\rm site}\le201^2 H_{100}$ as quadratic
forms. Inverting on centered functions and using \eqref{static} yields
$\tau_M(L)\ge201^{-2}T_{100}/\sq M\gtrsim_{B,A_0}L^{2+\delta}$.
\end{proof}

\section{Separated observations under arbitrary boundary conditions}\label{sec:static}
We condition on the values of an arbitrary collection of spins.
We call these spins \emph{pinned}. Let $\Lambda\subseteq\mathbb T_L$
be the set of unpinned sites and $\mu$ the conditional law on
$\Omega_\Lambda$. For $S\subseteq\mathbb T_L$, write $\mu_S$ for the
law of $\rsigma_S$ on $\Omega_S$, treating pinned spins as constants.
In Lemma~\ref{ratio} we will
bound the factor by which observing one set of spins changes the
probability of any assignment on a well-separated set. One set may
contain almost the entire torus, as in Section~\ref{sec:fine}.
From this comparison we will derive the $L^p$ estimate needed in
Section~\ref{sec:grid} for two strips whose separation grows with
the distance from a given point (Lemma~\ref{strips}).

\subsection{Likelihood ratios}
Order spin configurations coordinatewise, with $-1<+1$.
Ferromagnetic Ising weights satisfy the \emph{Fortuin--Kasteleyn--Ginibre
(FKG) lattice condition}
\[
 \mu(\sigma\vee\tau)\mu(\sigma\wedge\tau)
 \ge \mu(\sigma)\mu(\tau),
\]
for $\sigma,\tau\in\Omega_\Lambda$, where $\vee$ and $\wedge$ denote
coordinatewise maximum and minimum.
The inequality holds for each factor $\exp(\beta_c\sigma_x\sigma_y)$
in the Gibbs weight and hence for their product. The lattice condition
persists under pinning and marginalization
\cite[Proposition~3.4]{FLSUWZ}. By the FKG inequality, any two increasing
functions from $\Omega_\Lambda$ to $\mathbb R$ have nonnegative
covariance under $\mu$.

In particular, for $U\subseteq\mathbb T_L$ the heat-bath projection
$P_U$ preserves increasing functions. For $z\in U^c$, raising
$\sigma_z$ from $-1$ to $+1$
multiplies the weight of each configuration in $U$ by
$\exp(2\beta_c\sum_{x\in U,\,x\sim z}\sigma_x)$ before normalization,
where $x\sim z$ denotes adjacency. This factor is increasing, so by
FKG the change of law can only increase the mean of an increasing
function. Raising $\sigma_z$ in the function itself can only increase
the mean further.

The following comparison depends on the diameter of only one of
the two sets.
\begin{lemma}[Likelihood ratios for separated sets]\label{ratio}
Let $S,T$ be nonempty disjoint sets of unpinned sites, $d \coloneqq \dist(S,T)$
and $s \coloneqq 1+\diam S$. For arbitrary spin assignments $b\in\Omega_S$ and
$t\in\Omega_T$, set
$\mathcal R \coloneqq \mu(\rsigma_T=t\mid\rsigma_S=b)/\mu(\rsigma_T=t)$.
If $d\ge cs$ for $c>0$, then $\mathcal R$ and $1/\mathcal R$ are
bounded by a constant depending only on $c$. For some absolute
$\alpha\in(0,1)$,
\[
 |\mathcal R-1|\lesssim (s/d)^\alpha\qquad(d\ge s).
\]
\end{lemma}
\begin{proof}
Write $m(b,t) \coloneqq \mu(\rsigma_S=b,\rsigma_T=t)$ and
$p_b(t) \coloneqq \mu(\rsigma_T=t\mid\rsigma_S=b)$ for the joint and conditional
probabilities. Identify each constant assignment with its common
sign, denoted by $+$ or $-$. For $x,y\in\{-1,1\}$, expanding
$\log m(x,y)$ in the basis $1,x,y,xy$ gives real coefficients
$J,h_1,h_2$ such that
\[
 m(x,y)\propto\exp(Jxy+h_1x+h_2y),\qquad
 J=\tfrac14\log\frac{m(+,+)m(-,-)}{m(+,-)m(-,+)}.
\]
We will show that $|\log\mathcal R|\le 8J$ for arbitrary assignments,
then bound the interaction coefficient $J$ for large $d/s$ using
FK connections across disjoint annuli.

For $b,b'\in\Omega_S$ with $b\le b'$, the FKG lattice condition for
$m$ makes $w(t) \coloneqq m(b',t)/m(b,t)$ increasing in $t\in\Omega_T$.
Since $m(b,+)/m(b,-)$ is increasing in $b$, we have
$w(+)/w(-)\le e^{4J}$. Normalizing the two rows of $m$ gives
\[
 \frac{p_{b'}(t)}{p_b(t)}
 =\frac{w(t)}{\sum_{u\in\Omega_T}p_b(u)w(u)}
 \in [e^{-4J},e^{4J}],
\]
since the denominator lies between $w(-)$ and $w(+)$.
For arbitrary $b,b'$ compare
each with their coordinatewise minimum to obtain the same bounds
with $8J$ in place of $4J$. Averaging $p_{b'}(t)$ against the marginal
of $\rsigma_S$ gives $\mu(\rsigma_T=t)$, so $|\log\mathcal R|\le8J$.

Delete the pinned vertices, absorbing their interactions into external
fields. Contract $S$ to one vertex and $T$ to another. The joint law
of the two terminal spins is now proportional to $m(x,y)$.
Adding fields $-h_1,-h_2$ at the terminals makes this marginal law
proportional to $\exp(Jxy)$, so the covariance is $\tanh J$.
Other vertices may still carry fields.
By Ding, Song and Sun \cite[Corollary 1.3]{DSS}, this
covariance is at most the zero-field correlation on the contracted
graph. By ferromagnetic monotonicity the correlation can only increase
if we restore the deleted vertices and edges at zero field, keeping
$S$ and $T$ contracted separately.

By the Edwards--Sokal coupling, $\tanh J$ is thus at most the
probability that the two terminals are connected in the FK-Ising
model on the contracted graph at $\beta_c$.
For $d/s$ large, place disjoint square annuli of radii
$h,2h$ about a point of $S$, starting at $h=2s$ and multiplying by
four up to $d/8$. Cover each annulus by four $4h$ by $h$ rectangles
as in Figure~\ref{fig:crossings}. Adjacent rectangles overlap at the
corners. Any open path across the annulus must cross at least one
rectangle in the short direction, joining its two long sides by open
edges of that rectangle. Even given all
edges off the rectangle, the induced boundary condition is at most
wired, since both terminals lie away from the rectangle. The
rectangle crossing estimate of Duminil-Copin, Hongler and Nolin
\cite[arXiv version, Theorem~1]{RSW} therefore bounds the crossing
probability uniformly below one.

\begin{figure}[htbp]
\centering
\IsingCrossings
\caption{The arrows in (a) indicate the four crossing directions.
Each hatched corner belongs to two rectangles. In (b) the highlighted
path joins the two long sides of the top rectangle.}
\label{fig:crossings}
\end{figure}

Now condition only on the edges off the annulus. Each of the four
noncrossing events still has probability bounded below. Since these
events are decreasing, the FKG inequality for the FK measure
\cite[arXiv version, Theorem~2.3]{LS} bounds the probability of
their intersection below by the product of their probabilities.
Thus each annulus blocks the connection with conditional probability
at least some absolute $c_0>0$. Applying this bound successively
at $\asymp\log(d/s)$ annuli yields $\tanh J\lesssim(s/d)^\alpha$
for some $\alpha\in(0,1)$. The bound on $|\log\mathcal R|$ now gives
the stated decay for large $d/s$.

For $d\ge cs$, choose a sufficiently large absolute integer $K$.
If $d\ge K$, partition $S$ into $O_c(1)$ pieces of diameter at most
$d/K$. Change the assignment on one piece $S_*$ at a time, pinning
$S\setminus S_*$. Since $d/(1+\diam S_*)\ge K/2$, the large-distance
estimate just proved applies to $S_*,T$ under this pinning. Both before
and after the change, the conditional probability of $t$ is comparable
to its probability given just the spins on $S\setminus S_*$ in the law
$\mu$. Thus each change costs a constant factor. Multiplying these factors gives
$p_b(t)\asymp_c p_{b'}(t)$ for any $b,b'$. Averaging over $b'\sim\mu_S$
gives $p_b(t)\asymp_c\mu(\rsigma_T=t)$. If $d<K$, write
$\mathcal R=\mu(\rsigma_S=b\mid\rsigma_T=t)/\mu_S(b)$.
Both probabilities are bounded below since $S$ has only $O_c(1)$ sites
and at each site the conditional probability of the prescribed spin
is bounded away from zero. This bounds $\mathcal R$ and
$1/\mathcal R$. For $1\le d/s\le K$ it also gives the decay estimate
after increasing the absolute constant.
\end{proof}

\subsection{From likelihood ratios to an \texorpdfstring{$L^p$}{Lp} inequality}
In Section~\ref{sec:grid}, two strips $S,T\subseteq\mathbb T_L$ cross a
square annulus centered at $i$. Their separation grows in proportion
to the distance from $i$, yet their minimum separation can be much
smaller than either diameter. Lemma~\ref{ratio} then gives no uniform
bound for the whole strips. We seek an exponent $1\le p<2$ independent
of the strip lengths such that
\begin{equation}\label{lp}
 \E_\mu |UV|\le\|U\|_{p,\mu}\|V\|_{p,\mu}
\end{equation}
for all $U\colon\Omega_S\to\mathbb R$ and
$V\colon\Omega_T\to\mathbb R$.
Here $\|U\|_{p,\mu} \coloneqq (\E_\mu|U(\rsigma_S)|^p)^{1/p}$, and similarly for $V$.
Taking $p$ below the Cauchy--Schwarz exponent $2$ gives a gain on rare events.

We will pin spins along cuts that divide the annulus into regions
where Lemma~\ref{ratio} applies. We reduce \eqref{lp} to an entropy
inequality that passes from these conditionally independent regions
to their union with the same constant.

Let $g\colon\Omega_\Lambda\to[0,\infty)$ be a density with
$\E_\mu g=1$. For a set of sites $S\subseteq\mathbb T_L$, write
\[
 D \coloneqq \Ent_\mu g=\E_\mu[g\log g],\qquad
 D(S) \coloneqq \Ent_\mu\E_\mu[g\mid\rsigma_S],\qquad h(S) \coloneqq D-D(S).
\]
Thus $D(S)$ is the \emph{relative entropy} of the marginal of $g\mu$ on $S$
with respect to $\mu_S$. By the chain rule, $h(S)$ is the relative
entropy of $g\mu$ with respect to $\mu$ after conditioning both laws
on $\rsigma_S$, averaged over $\rsigma_S$ under $g\mu$. For a pair
$S,T$ we seek a constant $0<\kappa\le1$ such that for every density
\begin{equation}\label{ent}
 h(S)+h(T)\ge \kappa D,\qquad\text{equivalently}\qquad
 D(S)+D(T)\le(2-\kappa)D .
\end{equation}
Inequality \eqref{ent} implies \eqref{lp} with $p=2-\kappa$.
This implication is the symmetric case of
Nair's relative entropy criterion for hypercontractivity \cite[full version]{Nair}.
For a positive function $W$ on a finite probability space with law
$\lambda$, the entropy variational formula reads
\[
 \log\E_\lambda W=\sup_{\varphi\ge0,\,\E_\lambda\varphi=1}
 \big\{\E_\lambda[\varphi\log W]-\Ent_\lambda\varphi\big\}.
\]
For positive $U,V$, apply it to $W=U^p$ under $\mu_S$, using the
density $\varphi=\E_\mu[g\mid\rsigma_S]$. This gives
$p\E_\mu[g\log U]\le D(S)+\log\E_\mu U^p$. Adding the analogous
bound for $V$ and using \eqref{ent} gives
$\E_\mu[g\log(UV)]-D\le\log(\|U\|_{p,\mu}\|V\|_{p,\mu})$.
Taking the supremum over $g$ gives $\log\E_\mu[UV]$ on the left
by the same formula under $\mu$. For real $U,V$ apply this result
to $|U|+\varepsilon,|V|+\varepsilon$ and let $\varepsilon\downarrow0$.

\subsubsection*{Comparison with a product law}
For disjoint $S,T$, consider two laws on $\Omega_{S\cup T}$, the joint
law $\nu \coloneqq \mu_{S\cup T}$ and the product law $\rho \coloneqq \mu_S\otimes\mu_T$.
For $b\in\Omega_S$ and $t\in\Omega_T$, the likelihood ratio in
Lemma~\ref{ratio} is
\[
 \mathcal R(b,t)=\frac{\mu(\rsigma_S=b,\rsigma_T=t)}{\mu_S(b)\mu_T(t)}
 =\frac{d\nu}{d\rho}(b,t)\qquad(\rho(b,t)>0).
\]
We use this comparison to obtain the entropy inequality on each
of the regions separated by the cuts in the next subsection.

\begin{lemma}[Entropy bound from a likelihood ratio]\label{lem:product}
Let $S,T$ be disjoint. Suppose that for some $K\ge1$,
$K^{-1}\le\mathcal R(b,t)\le K$ whenever $\rho(b,t)>0$.
Then every density $g$ with respect to $\mu$ satisfies
\eqref{ent} with $\kappa=K^{-2}$, that is,
\[
 D(S)+D(T)\le(2-K^{-2})D .
\]
\end{lemma}
\begin{proof}
Replacing $g$ by $\bar g \coloneqq \E_\mu[g\mid\rsigma_{S\cup T}]$ preserves
$D(S)$ and $D(T)$ and can only decrease $D$. By the second form of
\eqref{ent}, it therefore suffices to prove the inequality for the
density $\bar g$ with respect to $\nu$.

Since $\bar g$ need not have mean one under $\rho$, we extend the
entropy definitions to any $v\colon\Omega_{S\cup T}\to[0,\infty)$.
For $\lambda\in\{\nu,\rho\}$ and $I\subseteq S\cup T$, set
\[
 h_\lambda(I) \coloneqq \inf_{a\colon\Omega_I\to(0,\infty)}
 \E_\lambda[v\log(v/a)-v+a],\qquad
 \Ent_\lambda v \coloneqq h_\lambda(\varnothing).
\]
Here $v/a$ denotes the pointwise quotient $v(\sigma)/a(\sigma_I)$.
Let $m_I \coloneqq \E_\lambda[v\mid\rsigma_I]$. The part of the expectation
that depends on $a$ is $\E_\lambda[a-m_I\log a]$. Pointwise,
$a-m_I\log a$ is minimized at $a=m_I$ if $m_I>0$ and tends to zero
as $a\downarrow0$ if $m_I=0$. Thus with $a=m_I+\varepsilon$ the
expectation in the definition of $h_\lambda(I)$ tends to the infimum
as $\varepsilon\downarrow0$. For $\E_\lambda v=1$ this gives
$h_\lambda(I)=\E_\lambda[v\log v]-\E_\lambda[m_I\log m_I]$,
as in the definition for densities.

The integrand is nonnegative and the likelihood ratio bound gives
$K^{-1}\rho\le\nu\le K\rho$. The first and third inequalities below
follow by comparing these measures, and the second by entropy
tensorization for the product law $\rho$.
\begin{equation}\label{prod}
 h_\nu(S)+h_\nu(T)\ge K^{-1}\{h_\rho(S)+h_\rho(T)\}
 \ge K^{-1}\Ent_\rho v\ge K^{-2}\Ent_\nu v .
\end{equation}
For $v=\bar g$, the law $\bar g\nu$ is the marginal of $g\mu$ on
$S\cup T$. Writing the left side of \eqref{prod} as
$2\Ent_\nu\bar g-D(S)-D(T)$ and rearranging gives
\[
 D(S)+D(T)\le(2-K^{-2})\Ent_\nu\bar g\le(2-K^{-2})D .
\]
This is \eqref{ent} with $\kappa=K^{-2}$.
\end{proof}

In particular, Lemmas~\ref{ratio} and~\ref{lem:product} give
\eqref{ent} with a constant depending only on $c>0$ when the two
nonempty sets satisfy $\dist(S,T)\ge c(1+\diam S)$.

\subsubsection*{Independent components and conditioning}
Pinning the spins along cuts can split the unpinned sites into
independent components. We first combine the entropy bounds on these
components and then average over the pinned spins.
For a general tensorization theorem see Beigi
and Gohari \cite[arXiv version, Theorem~12(ii)]{BG}.

\begin{lemma}[Tensorization and conditioning]\label{lem:conditioning}
\samepage
Let $S,T\subseteq\mathbb T_L$ and $0<\kappa\le1$.

\emph{(i)} Suppose $\mu$ is a product over a partition of $\Lambda$
into components $B$. If \eqref{ent} holds for $S\cap B,T\cap B$
under each $\mu_B$ with constant $\kappa$, then it holds for $S,T$
under $\mu$ with the same constant.
\par\nopagebreak
\emph{(ii)} Let $A\subseteq\Lambda$. If \eqref{ent} holds for
$S\setminus A,T\setminus A$ under the conditional law given $\rsigma_A$
with the same $\kappa$ for every assignment on $A$, then every
density $g$ with respect to $\mu$ satisfies
\begin{equation}\label{pins}
 \kappa h(A)\le h(A\cup S)+h(A\cup T)\le h(S)+h(T).
\end{equation}
\end{lemma}
\begin{proof}
For (i), order the components and expand $D(S)$ by the chain rule.
Let $B$ be the current component and $A$
the union of the preceding ones. Write $\lambda \coloneqq g\mu$ and let
$\lambda_{I\mid J}$, for $I,J\subseteq\Lambda$, denote the conditional law of $\rsigma_I$ given
$\rsigma_J$ under $\lambda$. Write $D_{\rm KL}(P\Vert Q)$ for the
relative entropy of a law $P$ with respect to a law $Q$ on the same space.
The contribution of $B$ to $D(S)$ is the left side below. We bound
it by conditioning on all preceding spins.
\[
 \E_\lambda D_{\rm KL}(\lambda_{S\cap B\mid S\cap A}\Vert\mu_{S\cap B})
 \le
 \E_\lambda D_{\rm KL}(\lambda_{S\cap B\mid A}\Vert\mu_{S\cap B}).
\]
The left side averages over $\rsigma_{S\cap A}$ and the right side
over $\rsigma_A$. Under $\mu$, the spins in $B$ are independent of
those in $A$, so the reference law is $\mu_{S\cap B}$ on both sides. Under $\lambda$,
the law given $\rsigma_{S\cap A}$ is a mixture of the laws given
$\rsigma_A$. Convexity of relative entropy gives the inequality.

Repeating the comparison for $T$ puts both terms under the same
conditioning on $\rsigma_A$. For each assignment
of positive $\lambda_A$-probability, apply \eqref{ent} to the law
$\lambda_{B\mid A}$ relative to $\mu_B$ on $B$. Averaging over
$\rsigma_A$ bounds the contribution of $B$ to $D(S)+D(T)$ by
$(2-\kappa)\E_\lambda D_{\rm KL}(\lambda_{B\mid A}\Vert\mu_B)$.
Summing these bounds over $B$ gives $(2-\kappa)D$ by the chain rule.

For (ii), fix $A$ as in the statement.
For $\xi\in\Omega_A$ with $(g\mu)_A(\xi)>0$, let $D_\xi$ be the relative
entropy of $g\mu$ with respect to $\mu$ after conditioning both laws
on $\rsigma_A=\xi$. For
$B\subseteq\mathbb T_L\setminus A$, let $D_\xi(B)$ be the relative
entropy of their marginals on $B$ and set $h_\xi(B) \coloneqq D_\xi-D_\xi(B)$.
Applying \eqref{ent} to the conditional density
$g(\xi,\cdot)/\E_\mu[g\mid\rsigma_A=\xi]$ on $\Omega_{\Lambda\setminus A}$
gives
\[
 \kappa D_\xi\le h_\xi(S\setminus A)+h_\xi(T\setminus A).
\]
Let $\E_\xi$ denote expectation over $\xi\sim(g\mu)_A$. By the chain
rule for relative entropy,
\[
 \E_\xi D_\xi=D-D(A)=h(A),\qquad
 \E_\xi D_\xi(B)=D(A\cup B)-D(A).
\]
Taking $B=S\setminus A$ and subtracting the second identity from
the first gives
$\E_\xi h_\xi(S\setminus A)=D-D(A\cup S)=h(A\cup S)$, and similarly
for $T$. Averaging the conditional inequality now gives the first
inequality in \eqref{pins}. The second follows from $D(S)\le D(A\cup S)$
and $D(T)\le D(A\cup T)$, since marginalization cannot increase relative
entropy.
\end{proof}

\subsection{Alternating cuts}
To apply Lemma~\ref{ratio} to portions of the strips $S,T$, pin the
spins outside the square annulus centered at $i\in\mathbb T_L$.
Inside the annulus take concentric square contours whose radii increase
by a constant factor (Figure~\ref{fig:cuts}(a) and (b)). The $j$th cut
$\mathcal C_j$ consists of the unpinned sites on the $j$th contour, counting
from the inside out. Pinning every other cut leaves independent regions
in each of which the ratio of the largest to the smallest radius is
bounded. We can then apply Lemma~\ref{ratio} within each region.

\begin{figure}[htbp]
\centering
\IsingAlternatingCuts
\caption{Alternating cuts. Thick contours are pinned and dashed contours
are left unpinned. Panels (a) and (b) show the same strips $S,T$ with
the even and odd cuts pinned, respectively. We draw the contours at
equal intervals for clarity. Their radii grow geometrically in
Lemma~\ref{strips}. In (c) the top and bottom
edges represent the same pinned row of the cylinder in Section~\ref{sec:grid}.}
\label{fig:cuts}
\end{figure}

Let $J_0,J_1\subseteq\Lambda$ be the unions of the even and odd cuts,
respectively.
For each $a=0,1$, suppose \eqref{ent} holds for $S\setminus J_a$
and $T\setminus J_a$ with the same $\kappa$ for all assignments
on $J_a$. Then \eqref{pins} with $A=J_a$ gives
$h(S)+h(T)\ge\kappa h(J_a)$.
Either $h(J_0)$ or $h(J_1)$ may be small compared with $D$.
To obtain a lower bound proportional to $D$, we will add the two
bounds and use the next lemma, which gives $h(J_0)+h(J_1)\ge D/2$.
In Section~\ref{sec:grid} we will also use the lemma to divide a
long cylinder into short rectangles.

\begin{lemma}[Entropy on alternating cuts]\label{cuts}
Let $\mathcal C_1,\ldots,\mathcal C_k\subseteq\mathbb T_L$ be disjoint sets of sites
such that the spin vectors
$X_j \coloneqq \rsigma_{\mathcal C_j}\in\Omega_{\mathcal C_j}$ form a Markov chain under $\mu$.
For $2\le j\le k$, condition on any history $(X_1,\ldots,X_{j-2})$
of positive $\mu$-probability. Suppose that under $\mu$ the conditional
law of $(X_{j-1},X_j)$ is within a factor $\sqrt{4/3}$ in both directions
of the product of its two conditional marginals. Let
$J_a \coloneqq \bigcup_{j\equiv a\bmod 2}\mathcal C_j$ for $a=0,1$. For every density
$g$ with respect to $\mu$,
\begin{equation}\label{alt}
 D(J_0)+D(J_1)\le\tfrac32D,\qquad h(J_0)+h(J_1)\ge\tfrac12 D.
\end{equation}
\end{lemma}
\begin{proof}
The result is immediate for $k=0$. For $1\le j\le k$ let
$I_j \coloneqq \bigcup_{\ell<j}\mathcal C_\ell$ be the union of all earlier cuts.
Let $I_j^*$ be the union of those earlier cuts whose indices have
the same parity as $j$. Define
\[
 d_j \coloneqq D(I_j\cup \mathcal C_j)-D(I_j),\qquad
 e_j \coloneqq D(I_j^*\cup \mathcal C_j)-D(I_j^*).
\]
Thus $d_j$ measures the increase in relative entropy when we reveal
$X_j$ after observing all earlier cuts. For $e_j$ we observe only the
earlier cuts of the same parity. Thus $\sum_j d_j=D(J_0\cup J_1)\le D$ and
$\sum_j e_j=D(J_0)+D(J_1)$.

Fix $2\le j\le k$ and let $H \coloneqq (X_1,\ldots,X_{j-2})$, empty for $j=2$.
For each $h$ with $(g\mu)(H=h)>0$, compare the two laws on
$\Omega_{\mathcal C_{j-1}}\times\Omega_{\mathcal C_j}$ given by
\[
 P_h \coloneqq (g\mu)((X_{j-1},X_j)\in\cdot\mid H=h),\qquad
 Q_h \coloneqq \mu((X_{j-1},X_j)\in\cdot\mid H=h).
\]
Use superscripts $(1)$ and $(2)$ for the marginals on $X_{j-1}$
and $X_j$, respectively. The hypothesis compares $Q_h$ with
$Q_h^{(1)}\otimes Q_h^{(2)}$. Thus \eqref{prod} with $\nu=Q_h$,
$v=dP_h/dQ_h$ and $K=\sqrt{4/3}$ yields \eqref{ent} with
$\kappa=3/4$, or equivalently
\[
 D_{\rm KL}(P_h^{(1)}\Vert Q_h^{(1)})
 +D_{\rm KL}(P_h^{(2)}\Vert Q_h^{(2)})
 \le\tfrac54 D_{\rm KL}(P_h\Vert Q_h).
\]
Average over the law of $H$ under $g\mu$. By the chain rule,
$D_{\rm KL}(P_h\Vert Q_h)$ averages to $d_{j-1}+d_j$ and
$D_{\rm KL}(P_h^{(1)}\Vert Q_h^{(1)})$ averages to $d_{j-1}$.

The second term on the left compares the laws of $X_j$ given $H$,
without observing $X_{j-1}$. To obtain $e_j$, we must retain only
the cuts in $I_j^*$. For example, when $j=4$ we replace $(X_1,X_2)$
by $X_2$. For $j\ge3$ the retained history includes $X_{j-2}$, so
the Markov property under $\mu$ gives
\[
 \mu(X_j\in\cdot\mid H)=\mu(X_j\in\cdot\mid X_{j-2})
 =\mu(X_j\in\cdot\mid\rsigma_{I_j^*}).
\]
For $j=2$ both histories are empty. Under $g\mu$, keeping only
$\rsigma_{I_j^*}$ mixes the conditional laws given $H$. Since the
reference law stays the same, convexity shows that the average of
the second term is at least $e_j$. Hence
\[
 d_{j-1}+e_j\le\tfrac54(d_{j-1}+d_j),\qquad
 e_j\le\tfrac14 d_{j-1}+\tfrac54 d_j .
\]
Summing for $2\le j\le k$ and adding $e_1=d_1$ gives
$\sum_j e_j\le\tfrac32\sum_j d_j\le\tfrac32D$, as required.
\end{proof}

We now return to the annulus. Only the separation of $S$ and $T$
matters here. Neither set needs to be a connected strip.

\begin{lemma}[Separated sets in an annulus]\label{strips}
Let $i\in\mathbb T_L$, $1<w<n$, $r\ge100$ and $nr\le L/100$.
Pin the complement of the annulus $wr<\dist(i,x)\le nr$ and any
additional sites. Let $\mu$ be the resulting conditional law.
Suppose that for some $b>0$ the sets $S,T$ of remaining sites satisfy
\[
 \dist(x,y)\ge b\,\dist(i,x)\qquad(x\in S,\ y\in T).
\]
Then there is a $p\in[1,2)$ depending only on $b$ such that for all
$U\colon\Omega_S\to\mathbb R$ and $V\colon\Omega_T\to\mathbb R$,
\[
 \E_\mu |UV|\le\|U\|_{p,\mu}\|V\|_{p,\mu}.
\]
\end{lemma}
\begin{proof}
Choose a sufficiently large absolute integer $K$. For each integer
$j\ge1$ with $K^j\lceil wr\rceil<nr$, let $\mathcal C_j$ consist of the unpinned
sites on the square contour of that radius about $i$. The spin vectors
$\rsigma_{\mathcal C_j}$ form a Markov chain by separation. For successive
nonempty contours the ratio of one plus the smaller diameter to the
separation is $O(1/K)$.
Even after pinning the earlier contours, the decay estimate in
Lemma~\ref{ratio} bounds the deviation of the likelihood ratio from
one by $O(K^{-\alpha})$. For large enough $K$, the ratio and its
reciprocal are therefore at most $\sqrt{4/3}$, as required by
Lemma~\ref{cuts}.
A pair containing an empty cut satisfies the condition trivially.

Pinning either alternating union $J_a$ leaves independent components
in each of which the largest radius is at most $2K^2$ times the smallest.
Within a component the portions of $S,T$ therefore have separation
at least a constant depending only on $b$ times one plus the diameter
of the portion of $S$. Lemmas~\ref{ratio} and~\ref{lem:product}
therefore give a common constant $\kappa_b>0$ in \eqref{ent}, taking
constant one if a portion is empty. Apply Lemma~\ref{lem:conditioning}(i)
to combine the components, then sum \eqref{pins} from part (ii)
over $a=0,1$. By \eqref{alt},
\[
 2\{h(S)+h(T)\}\ge\kappa_b\{h(J_0)+h(J_1)\}\ge\kappa_b D/2 .
\]
Thus \eqref{lp} holds with $p=2-\kappa_b/4$.
\end{proof}

\section{Concentration of Dirichlet energy on rare events}\label{sec:fine}
To prove Proposition~\ref{fine}, fix $w>1$ and $q,\eta>0$ and assume
$r\ge100$, $n>2w$ and $L\ge100n^2r$. For $i\in\Lambda_r$, recall $U_i=\B(i,r)$ and put
\[
 W_i \coloneqq \B(i,wr),\qquad
 C_i \coloneqq \B(i,2wr),\qquad O_i \coloneqq \B(i,nr)^c .
\]
We seek events $A_i$ of conditional probability at most $q$ given the
spins on $W_i\cup O_i$ (Figure~\ref{fig:squares}). For $f=H_r^{-1}M\in L^2(\pi)$, the integrals of
$|D_i f|^2$ over $A_i$ must sum to at least $(1-\eta)T_r$.

The function $f$ is increasing since $f=\int_0^\infty e^{-tH_r}M\,dt$
and each heat-bath update preserves increasing functions. We will
construct increasing functions $g_i\in L^2(\pi)$ by smoothing $f$
locally. First we explain what we need from these functions.
Define $g_i^\pm\colon\Omega_{C_i^c}\to\mathbb R$ by
$g_i^\pm(\tau) \coloneqq g_i(\pm_{C_i},\tau)$,
with every spin in $C_i$ set to the indicated sign. Define
$b_i\colon\Omega_{C_i^c}\to[0,\infty)$ and $l_i\colon\Omega_{O_i}\to[0,\infty)$ by
\[
 b_i \coloneqq g_i^+-g_i^-,\qquad l_i \coloneqq \E_\pi[b_i\mid\rsigma_{O_i}].
\]
For each configuration outside $C_i$, monotonicity makes $g_i^+$
and $g_i^-$ the maximum and minimum over the spins in $C_i$.
Since $U_i\subseteq C_i$, the oscillation $b_i$ bounds $|D_i g_i|$.
The oscillation depends only on spins outside $C_i$, at distance
greater than $wr$ from $W_i$.

\begin{figure}[htbp]
\centering
\IsingSquares
\caption{The hatched regions are $W_i$ and $O_i$. For the events
$A_i$ constructed below, fixing the spins on $O_i$ leaves only the
spins in the shaded annulus $C_i^c\setminus O_i$ to determine $A_i$.
The gap of width $wr$ separates this
annulus from $W_i$. Panel (b) shows the radii along the dashed arrow
in (a). Distances are schematic.}
\label{fig:squares}
\end{figure}

We will choose an integer $m$ large in terms of $w,\eta$ for the
smoothing, then take $n$ large compared with $m$. Our two goals are
\begin{align}
 \sum_i\sq{D_i(f-g_i)}&\le\eta T_r/4,\label{smooth}\\
 \sum_i\sq{l_i}&=o_m(1)\,T_r\qquad(n\to\infty).\label{first}
\end{align}
The limit is uniform in $r\ge100$ and $L\ge100n^2r$ with $m$ fixed.
We smooth $f$ by local updates conditioned on visiting each selected
block at least once. This conditioning costs little in \eqref{smooth}
(Lemma~\ref{lem:smooth}). For \eqref{first}, it lets us compare the
sequence of updates with a single resampling of the union of the
blocks (Lemma~\ref{cover}). We use this comparison to bound mean
oscillations by covariances with bounded local functions.

In estimating $(\sum_i\sq{l_i})^{1/2}$, we will gain a factor $1/n$ by localizing
$H_r f=M$ to squares of side comparable to $nr$. Each square contains
$O(n^2)$ block centers, so Cauchy--Schwarz alone could lose a factor
$n$ when we sum the local functions. Lemma~\ref{lem:covsum} uses decay of
correlations to reduce this loss to $o(n)$.

Assume \eqref{smooth} and \eqref{first} for now. For a threshold
$K>0$ to be chosen below, take $A_i \coloneqq \{b_i>K l_i\}$.
By Markov's inequality $\pi(A_i\mid\rsigma_{O_i})\le1/K$, also when
$l_i=0$ since then $b_i=0$ almost surely. With $O_i$ pinned the event
depends only on spins in $C_i^c\setminus O_i$. Apply Lemma~\ref{ratio}
to $W_i$ and $C_i^c\setminus O_i$ and sum over the assignments
on the latter set for which $A_i$ holds. The gap of width $wr$ gives
$\pi(A_i\mid\rsigma_{W_i},\rsigma_{O_i})\lesssim1/K$ uniformly in $n,r,L$.
Choose $K$ so that this bound is at most $q$. Then
\[
 \sum_i\sq{\one_{A_i^c}D_i f}
 \le 2\sum_i\sq{D_i(f-g_i)}+2K^2\sum_i\sq{l_i}\le\eta T_r
\]
for all sufficiently large $n$. It remains to construct $g_i$ and
prove \eqref{smooth} and \eqref{first}.

\subsection{Localizing \texorpdfstring{$H_r f=M$}{H\string_r f = M}}
For each tile we will form a local version of $M=\sum_i D_i f$
by weighting the gradients near that tile. We will bound the sum
of the squared norms of these local sums in terms of $\sq M$ and
$T_r$. We need this bound
at scale $mr$ to control the smoothing error in \eqref{smooth} and
at scale $nr$ to sum covariances in the proof of \eqref{first}.

For each $\ell\in\{m,n\}$, let $\mathcal T_\ell$ be a tiling of the
torus by half-open squares of side between $\ell r/32$ and $\ell r/16$.
For each tile $T\in\mathcal T_\ell$, write $o_T$ for its center.
Even when $o_T$ is off the lattice, $\B(o_T,s)$
denotes the set of sites within periodic maximum distance $s$ of $o_T$.
The indices $i,j$ range over the fine block centers in $\Lambda_r$.
We abbreviate $i\in\Lambda_r\cap T$ to $i\in T$ and, when the scale
is clear, $\sum_{T\in\mathcal T_\ell}$ to $\sum_T$.

For $i\in\Lambda_r$ start with
\[
 h_T(i) \coloneqq \big(1-4\dist(i,o_T)/(\ell r)\big)_+ .
\]
At scale $m$ we will sample blocks in proportion to their weights.
To give each selected block a minimum chance of being sampled, when
$\ell=m$ replace $h_T(i)$ by zero wherever $h_T(i)<1/m$. At either scale put
\[
 \psi_T(i) \coloneqq \frac{h_T(i)}{(\sum_{T'\in\mathcal T_\ell}h_{T'}(i)^2)^{1/2}},
 \qquad K_T^{(\ell)} \coloneqq \sum_{i\in\Lambda_r}\psi_T(i)D_i .
\]
The denominator is $\asymp1$ since only $O(1)$ tiles contribute at
$i$ and the tile containing $i$ has $h_T(i)\ge7/8$. Thus
$\psi_T(i)\gtrsim1$ within $\ell r/10$ of $o_T$. The sum defining
$K_T^{(\ell)}$ includes centers outside $T$ with positive weight.

\begin{lemma}[Localization of the block gradients]\label{lem:local}
Let $f=H_r^{-1}M$ and $2\le m<n$. For $\ell\in\{m,n\}$, the
weighted sums $K_T^{(\ell)}f=\sum_i\psi_T(i)D_i f$ satisfy
\begin{equation}\label{local}
 \sum_{T\in\mathcal T_\ell}\sq{K_T^{(\ell)} f}
 \le \sq M+C\ell^{-2}T_r\lesssim \ell^{-2}T_r .
\end{equation}
\end{lemma}
\begin{proof}
Only overlapping or adjacent blocks can increase the sum of squared
norms when we localize. Since $\sum_T\psi_T(i)^2=1$ at each center,
$\sum_T\psi_T(i)\psi_T(j)=1-\frac12\sum_T(\psi_T(i)-\psi_T(j))^2$.
Expanding the squares and using $\sum_iD_i f=M$ gives
\begin{align*}
 \sum_{T\in\mathcal T_\ell}\sq{K_T^{(\ell)} f}
 &=\sum_{i,j}\ip{D_i f}{D_j f}\sum_T\psi_T(i)\psi_T(j)\\
 &=\sq M-\tfrac12\sum_{i,j}\ip{D_i f}{D_j f}
       \sum_T(\psi_T(i)-\psi_T(j))^2 .
\end{align*}
If $U_i$ and $U_j$ are disjoint and nonadjacent, the orthogonal
projections $D_i,D_j$ commute. Their product is then an orthogonal
projection, so
\[
 \ip{D_i f}{D_j f}=\ip f{D_iD_j f}=\sq{D_iD_j f}\ge0 .
\]
The minus sign in the expansion makes the contribution of each
such pair nonpositive. We may therefore omit these pairs when
bounding $\sum_T\sq{K_T^{(\ell)} f}$ from above.

Write $i\sim j$ if $U_i$ and $U_j$ overlap or are adjacent.
Then $\dist(i,j)\le 2r+1$, so each weight before the cutoff changes
by $O(1/\ell)$ between $i$ and $j$. The cutoff changes each value
by at most $1/\ell$. Only $O(1)$ coordinates contribute at either
center, and the normalizing factors are bounded away from zero, so
\[
 \sum_T(\psi_T(i)-\psi_T(j))^2\lesssim\ell^{-2}.
\]
Summing over the remaining ordered pairs and using Cauchy--Schwarz
and $2ab\le a^2+b^2$, we obtain
\begin{align*}
 \sum_T\sq{K_T^{(\ell)} f}-\sq M
 &\lesssim \ell^{-2}\sum_{i\sim j}|\ip{D_i f}{D_j f}|\\
 &\lesssim \ell^{-2}\sum_{i\sim j}(\sq{D_i f}+\sq{D_j f})
 \lesssim \ell^{-2}T_r .
\end{align*}
Here each $i$ has only $O(1)$ neighbors by the grid spacing, and
$\sum_i\sq{D_i f}=T_r$. By Lemma~\ref{lem:static} and $L\ge100n^2r$,
$\sq M/T_r\lesssim(r/L)^{7/4}\lesssim n^{-7/2}\le\ell^{-2}$.
\end{proof}

\subsection{Smoothing at scale \texorpdfstring{$mr$}{mr}}
Take $m$ sufficiently large with $32w\le m<n$.
For $T\in\mathcal T_m$ write $K_T \coloneqq K_T^{(m)}$. We use the same
smoothing for all centers in $T$. Its update region $V_T$ is the
union of all blocks with positive weight. Put
\[
 J_T \coloneqq \{j\in\Lambda_r:\psi_T(j)>0\},\qquad
 V_T \coloneqq \bigcup_{j\in J_T}U_j,\qquad
 \lambda_T \coloneqq \sum_{j\in J_T}\psi_T(j).
\]
By the cutoff, $J_T=\Lambda_r\cap\B(o_T,(m-1)r/4)$. The grid
spacing and the lower bound on weights within $mr/10$ of $o_T$
give $|J_T|\asymp\lambda_T\asymp m^2$.

At each step independently choose $j\in J_T$ with probability
$\psi_T(j)/\lambda_T$ and update $U_j$. The one-step operator on
$L^2(\pi)$ is
\[
 S_T \coloneqq \sum_{j\in J_T}\frac{\psi_T(j)}{\lambda_T}P_{U_j}
     =\mathrm{Id}-K_T/\lambda_T .
\]
Take $N \coloneqq \lceil m^{7/2}\rceil$ steps. This gives each block many
chances to be chosen while keeping $N/m^4$ small, as needed below.
Let $G_T$ be the event that every $j\in J_T$ occurs in the sequence
$\omega \coloneqq (j_1,\ldots,j_N)$. Since $\psi_T(j)\gtrsim m^{-1}$ on $J_T$, each $j$ is chosen
with probability at least $c m^{-3}$ per step. A union bound gives
\[
 \delta_T \coloneqq \Pr(G_T^c)\le |J_T|(1-cm^{-3})^N
 \lesssim m^2 e^{-c\sqrt m}.
\]
Define operators on $L^2(\pi)$ by
\[
 Q_\omega \coloneqq P_{U_{j_1}}\cdots P_{U_{j_N}},\qquad
 Q_T \coloneqq \E_\omega[Q_\omega\mid G_T].
\]
Independence gives $\E_\omega Q_\omega=S_T^N$. Reversing $\omega$
takes $Q_\omega$ to its adjoint and preserves the law given $G_T$,
so $Q_T$ is self-adjoint. Conditioning on $G_T$ will let us compare
$Q_T$ with a single update of $V_T$ in Lemma~\ref{cover}.

\begin{lemma}[Smoothing by a fixed number of updates]\label{lem:smooth}
For $T\in\mathcal T_m$ and $i\in T$ set $g_i \coloneqq\nobreak Q_T f$. These functions are
increasing and, for all sufficiently large $m<n$, satisfy
\[
 \sum_{i\in\Lambda_r}\sq{D_i(f-g_i)}\lesssim m^{-1/2}T_r .
\]
\end{lemma}
\begin{proof}
Every update preserves monotonicity. We first estimate the error
without conditioning. The spectrum of $S_T$ lies in $[0,1]$ since
it is a convex combination of orthogonal projections. For
$v \coloneqq f-S_T^N f$, the weight bound on $T$ and
$(1-(1-x)^N)^2\le Nx$ for $0\le x\le1$ give
\[
 \sum_{i\in T}\sq{D_i v}\lesssim\ip v{K_T v}
 \le (N/\lambda_T)\sq{K_T f}.
\]
Summing and using Lemma~\ref{lem:local} with $\ell=m$ gives
\[
 \sum_{T\in\mathcal T_m}\sum_{i\in\Lambda_r\cap T}\sq{D_i(f-S_T^N f)}
 \lesssim N m^{-4}T_r .
\]
For the cost of conditioning, write
$Q_T f-S_T^N f=\E_\omega[(\one_{G_T}/(1-\delta_T)-1)(Q_\omega f-f)]$.
By Cauchy--Schwarz, contractivity of $Q_\omega$ and
$1-(1-x)^N\le Nx$,
\begin{align*}
 \sq{Q_T f-S_T^N f}
 &\le \frac{\delta_T}{1-\delta_T}\E_\omega\sq{Q_\omega f-f}\\
 &\le \frac{2\delta_T}{1-\delta_T}\ip f{(\mathrm{Id}-S_T^N)f}
 \lesssim \delta_T(N/\lambda_T)\ip f{K_T f}.
\end{align*}
Since each $D_i$ contracts the norm, we count this bound at most
$O(m^2)$ times per tile. This cancels the factor $1/\lambda_T$ up
to a constant. Using $\sum_T\ip f{K_T f}\lesssim T_r$ by bounded
overlap, we obtain
\[
 \sum_T\sum_{i\in T}\sq{D_i(Q_T f-S_T^N f)}
 \lesssim N m^2 e^{-c\sqrt m}T_r .
\]
Combining the two estimates and substituting $N=\lceil m^{7/2}\rceil$
proves the lemma.
\end{proof}

We now fix $m\ge32w$ large enough in terms of $w,\eta$ for
Lemma~\ref{lem:smooth} to give \eqref{smooth}.

\subsection{Comparing a sequence of updates with one resampling}
It remains to show that the conditional mean oscillations satisfy
$\sum_i\sq{l_i}=o_m(1)T_r$ as $n\to\infty$. We compare $Q_T$, the
kernel for $N$ updates conditioned on visiting every selected block,
with a single heat-bath update $P_{V_T}$ of their union.
Lemma~\ref{lem:bounded} uses the upper bound to obtain bounded local
test functions. The lower bound carries over to the unconditioned
kernel $S_T^N$. In Lemma~\ref{lem:transfer} it gives geometric decay
of the error as we approximate $P_{V_T}$ by powers of $S_T^N$.

We first record the size of the update region. For $T\in\mathcal T_m$ and $i\in T$ we have
$\B(i,mr/8)\subseteq V_T\subseteq\B(i,mr)$. Indeed, each site in
the smaller square has a grid center within $0.575r$, at distance
at most $mr/32+mr/8+0.575r\le(m-1)r/4$ from $o_T$. The other
inclusion follows from the definition of $J_T$.

\begin{lemma}[Resampling the union of the selected blocks]\label{cover}
For every $T\in\mathcal T_m$, the transition probabilities satisfy
\[
 c_m P_{V_T}\le Q_T\le C_m P_{V_T},\qquad
 S_T^N\ge (1-\delta_T)c_m P_{V_T}.
\]
The inequalities hold entrywise, with $0<c_m<1<C_m$ depending
only on $m$.
\end{lemma}
\begin{proof}
Fix the exterior of $V \coloneqq V_T$ and let $\mu$ be the conditional law
on $\Omega_V$. Start from a point mass and fix $\omega\in G_T$.
After $t$ steps we exclude $I_t\subseteq V$ from the comparison.
On $V\setminus I_t$ the ratio of the current marginal to that of $\mu$
will lie in $[C_m^{-t},C_m^t]$. For $I_0 \coloneqq V$ it is one.

At step $t$ write $I \coloneqq I_{t-1}$ and let $\nu,\nu'$ be the laws
before and after updating $U \coloneqq U_{j_t}$. The sites
$B \coloneqq I\setminus U$ remain excluded. To ensure the separation
needed for Lemma~\ref{ratio}, we also exclude a strip inside $U$ next to $B$.
Set
\[
 I_t \coloneqq B\cup\{x\in U:\dist(x,B)\le r/(8N)\},\qquad
 \dist(x,\varnothing) \coloneqq \infty .
\]
Each site in $I_t$ is within $r/(8N)$ of a site in $B$, so we can
trace any site left in $I_N$ back to $I_0$ in $N$ steps of total
length at most $r/8$.

Put $A \coloneqq U\setminus I_t$ and $E \coloneqq V\setminus(I\cup U)$.
Then $V\setminus I_t=E\cup A$. The spins on $E\cup B=V\setminus U$ do not change.
For $\xi\in\Omega_E$ with $\nu_E(\xi)>0$,
\[
 \nu'(\rsigma_A\in\cdot\mid\rsigma_E=\xi)
 =\sum_{b\in\Omega_B}\nu(\rsigma_B=b\mid\rsigma_E=\xi)
   \,\mu(\rsigma_A\in\cdot\mid\rsigma_E=\xi,\rsigma_B=b).
\]
When $A,B$ are nonempty, $\diam B\le2mr$ and $\dist(B,A)>r/(8N)$.
By Lemma~\ref{ratio} with $E$ and $V^c$ pinned, each law in the mixture
is within a factor $C_m$ of $\mu(\rsigma_A\in\cdot\mid\rsigma_E=\xi)$
in both directions. If either set is empty, the laws agree.
Since $E\subseteq V\setminus I$, the previous bounds pass to $E$ by
marginalization. Multiplying by the conditional probabilities on $A$
costs at most a factor $C_m$ on $E\cup A$.

It remains to see that the final excluded set is empty. The grid
centers in $J_T$ form a Cartesian product, so $V$ is a rectangle.
For each $x\in V$ some $U_j$, $j\in J_T$, contains $\B(x,r/8)\cap V$.
Indeed, in each coordinate choose the nearest center in the
corresponding interval of grid centers. Between the extreme centers
the distance is at most $0.575r$. Beyond either extreme, its block
reaches the edge of $V$ and extends at least $r$ inward from $x$.

If $x_N\in I_N$, trace
backwards by taking $x_{t-1}\in I_{t-1}\setminus U_{j_t}$ within
$r/(8N)$ of $x_t$. All these sites lie within $r/8$ of $x_0$.
The step visiting a block containing $\B(x_0,r/8)\cap V$ thus
contradicts $x_{t-1}\notin U_{j_t}$. Starting from equality on
the empty set, we have compared the full laws after $N$ steps
at a cost depending only on $m$. Averaging over $\omega$ given
$G_T$ proves the bounds on $Q_T$. The lower bound on $S_T^N$
follows by retaining the contribution of $G_T$.
\end{proof}

\subsection{Conditional first moments}\label{sec:means}
We now prove \eqref{first} by duality. Recall that
$l_i=\E_\pi[b_i\mid\rsigma_{O_i}]$ is the mean oscillation given the
spins outside $\B(i,nr)$. To bound $(\sum_i\sq{l_i})^{1/2}$, take
functions $a_i\colon\Omega_{O_i}\to[0,\infty)$ with $\sum_i\sq{a_i}\le1$.
Then $\sum_i\E_\pi[a_i l_i]=\sum_i\E_\pi[a_i b_i]$. We will bound
the right side uniformly in these functions.

\subsubsection*{From oscillations to covariances}
Fix $T\in\mathcal T_m$ and $i\in T$. Recall that $b_i=g_i^+-g_i^-$
is the oscillation of $g_i=Q_T f$ as the spins in $C_i=\B(i,2wr)$
vary. The two extremes correspond to the events
$E_\pm \coloneqq \{\sigma\in\Omega:\sigma_{C_i}=\pm_{C_i}\}$. Define
$\phi_i,Y_i\in L^2(\pi)$ by
\[
 \phi_i \coloneqq \frac{\one_{E_+}}{\pi(E_+)}-\frac{\one_{E_-}}{\pi(E_-)},
 \qquad Y_i \coloneqq Q_T\phi_i .
\]
The two densities in $\phi_i$ can be large. In the covariance of $g_i$
and $\phi_i$ given the exterior of $V_T$, self-adjointness lets us
move $Q_T$ from $f$ to $\phi_i$ to obtain the bounded test function $Y_i$.

\begin{lemma}[Mean oscillation and local covariance]\label{lem:bounded}
For $T\in\mathcal T_m$ and $i\in T$, $Y_i$ is increasing and depends
only on spins in $V_T$ and its external vertex boundary. Moreover,
\begin{equation}\label{bounded}
 \|Y_i\|_\infty\lesssim_m 1,\qquad
 \E_\pi[a_i b_i]\lesssim_m\ip{D_{V_T}f}{a_iY_i}.
\end{equation}
\end{lemma}
\begin{proof}
Every update in $Q_T$ preserves monotonicity and uses only spins
in $V_T$ and on its external boundary. For an exterior configuration
$\xi\in\Omega_{V_T^c}$ write $\mu_\xi \coloneqq \pi(\cdot\mid\rsigma_{V_T^c}=\xi)$
on $\Omega_{V_T}$. Since $m\ge32w$ and $\B(i,mr/8)\subseteq V_T$,
$C_i$ and $V_T^c$ are separated by at least $mr/16$. Applying
Lemma~\ref{ratio} under $\pi$ before pinning the exterior gives
\[
 \frac{\mu_\xi(E_\pm)}{\pi(E_\pm)}
 =\frac{\pi(\rsigma_{V_T^c}=\xi\mid E_\pm)}
        {\pi(\rsigma_{V_T^c}=\xi)}\asymp 1 .
\]
By Lemma~\ref{cover}, $Q_T\one_{E_\pm}\le C_m\mu_\xi(E_\pm)$
on this exterior, giving the bound on $Y_i$.

For the second estimate, fix the exterior spins at $\xi$ and write
\begin{align*}
 \Cov_{\mu_\xi}(g_i,\phi_i)
 & =\frac{\mu_\xi(E_+)}{\pi(E_+)}
       \{\E_{\mu_\xi}[g_i\mid E_+]-\E_{\mu_\xi} g_i\}\\
 &\quad+\frac{\mu_\xi(E_-)}{\pi(E_-)}
       \{\E_{\mu_\xi} g_i-\E_{\mu_\xi}[g_i\mid E_-]\}.
\end{align*}
Both differences are nonnegative by FKG. In $\E_{\mu_\xi} g_i^\pm$ we
set the spins in $C_i$ to the indicated sign only in the argument
of $g_i$. Conditioning on $E_\pm$ also affects the law of the
remaining spins. Since $g_i^\pm$ are increasing in those spins, FKG gives
\[
 \E_{\mu_\xi}[g_i\mid E_+]=\E_{\mu_\xi}[g_i^+\mid E_+]\ge\E_{\mu_\xi} g_i^+,\qquad
 \E_{\mu_\xi}[g_i\mid E_-]=\E_{\mu_\xi}[g_i^-\mid E_-]\le\E_{\mu_\xi} g_i^- .
\]
Thus the two differences in the covariance sum to at least
$\E_{\mu_\xi} b_i$. The coefficients are bounded below by the ratio
estimate above. Since $O_i\subseteq V_T^c$, fixing $\xi$ fixes $a_i$.
Multiply by $a_i\ge0$ and average over $\xi\sim\pi_{V_T^c}$ to get
\begin{align*}
 \E_\pi[a_i b_i]
 &\lesssim_m \E_{\xi\sim\pi_{V_T^c}}
    [a_i(\xi_{O_i})\Cov_{\mu_\xi}(g_i,\phi_i)]\\
 &=\ip{D_{V_T}g_i}{a_i\phi_i}
 =\ip{D_{V_T}f}{a_iY_i}.
\end{align*}
The first equality subtracts the conditional mean of $g_i$ given
the exterior. For the second, $Q_T$ is self-adjoint and commutes
with $D_{V_T}$ and with multiplication by $a_i$ since all updates
lie inside $V_T$.
\end{proof}

\subsubsection*{From local covariances to block gradients}
To use Lemma~\ref{lem:local}, we want $K_T f$ in place of $D_{V_T}f$
in \eqref{bounded}. Repeated updates of the fine blocks, now without
conditioning on $G_T$, approximate a single resampling of $V_T$.
Since $S_T P_{V_T}=P_{V_T}$ and $\mathrm{Id}-S_T=K_T/\lambda_T$,
telescoping over $kN$ updates gives, for any integer $k\ge1$,
\[
 D_{V_T}f
 ={\underbrace{\frac{1}{\lambda_T}\sum_{s=0}^{kN-1}S_T^s K_T f}_{f-S_T^{kN}f}}
  +S_T^{kN}D_{V_T}f .
\]
Moving the powers of $S_T$ in the first term onto $Y_i$ in
\eqref{bounded} gives $Y_{i,k}$ below. The second term is the error,
whose $L^2(\pi)$ norm decays geometrically in $k$.

\begin{lemma}[Reduction to fine updates]\label{lem:transfer}
\samepage
There is a constant $0<\rho_m<1$ depending only on $m$ such that
for every $T\in\mathcal T_m$ and integer $k\ge1$,
\begin{equation}\label{mixing}
 \|S_T^{kN}D_{V_T}f\|_2\le\rho_m^k\|D_{V_T}f\|_2 .
\end{equation}
\nopagebreak
For $i\in T$ put $Y_{i,k} \coloneqq \lambda_T^{-1}\sum_{s=0}^{kN-1}S_T^sY_i$.
These functions are increasing, depend only on spins in $V_T$ and
on its external boundary, and satisfy $\|Y_{i,k}\|_\infty\lesssim_m k$.
For all $a_i\colon\Omega_{O_i}\to[0,\infty)$ with $\sum_i\sq{a_i}\le1$,
\begin{equation}\label{transfer}
 \sum_i\E_\pi[a_i b_i]\lesssim_m
 \sum_{T\in\mathcal T_m}\sum_{i\in T}\ip{K_T f}{a_iY_{i,k}}
 +\rho_m^k\sqrt{T_r}.
\end{equation}
\end{lemma}
\begin{proof}
Since $\delta_T\le1/2$, Lemma~\ref{cover} gives
$S_T^N=(1-\rho_m)P_{V_T}+\rho_m R_T$ with $\rho_m \coloneqq 1-c_m/2$.
The remainder $R_T$ is a Markov kernel preserving $\pi$, hence an
$L^2(\pi)$ contraction. Each update preserves the conditional mean
given the exterior of $V_T$. Thus $P_{V_T}$ vanishes on $D_{V_T}f$
and on all its iterates under $S_T$, giving \eqref{mixing}.

To sum the errors over $i$, take $k=1$ in the decomposition above.
The reverse triangle inequality, \eqref{mixing} and the $L^2(\pi)$
contractivity of $S_T$ give
\[
 (1-\rho_m)\|D_{V_T}f\|_2
 \le\|(\mathrm{Id}-S_T^N)f\|_2
 \le (N/\lambda_T)\|K_T f\|_2 .
\]
Each tile contains $O(m^2)$ centers, so Lemma~\ref{lem:local} gives
$\sum_T\sum_{i\in T}\sq{D_{V_T}f}\lesssim_m T_r$.

For general $k$, take the inner product of the decomposition with
$a_iY_i$. Since $S_T$ is self-adjoint and commutes with multiplication
by $a_i$,
\[
 \ip{D_{V_T}f}{a_iY_i}
 =\ip{K_T f}{a_iY_{i,k}}+\ip{S_T^{kN}D_{V_T}f}{a_iY_i}.
\]
By Cauchy--Schwarz, \eqref{mixing} and $\sum_i\sq{a_iY_i}\lesssim_m1$,
the last terms sum in absolute value to $O_m(\rho_m^k\sqrt{T_r})$.
Now \eqref{bounded} gives \eqref{transfer}. Each $S_T^sY_i$ is increasing, depends only on spins in $V_T$
and on its external boundary, and has norm at most $\|Y_i\|_\infty$
in $L^\infty$. Since $N/\lambda_T\lesssim_m 1$, the claims about
$Y_{i,k}$ follow from Lemma~\ref{lem:bounded}.
\end{proof}

\subsubsection*{Summing the covariances}
To obtain a factor $1/n$ from Lemma~\ref{lem:local}, we regroup
the terms in \eqref{transfer} on the larger tiles of $\mathcal T_n$.
For each $T'\in\mathcal T_n$ we want to center all $Y_{i,k}$ with
$i\in T'$ under the same conditional law while keeping the $a_i$ fixed.
We will therefore condition on the spins outside $Z_{T'} \coloneqq \B(o_{T'},nr/3)$.
This square contains every block with positive weight in $K_{T'}^{(n)}$
and lies in $O_i^c$ for every $i\in T'$.

Fix $i\in T'$ and let $T\in\mathcal T_m$ be its smaller tile.
Recall that $\psi_{T'}(j)\gtrsim1$ within $nr/10$ of $o_{T'}$.
For $j\in J_T$ we have
$\dist(j,o_{T'})\le mr+nr/32\le nr/10$ for $n$ large compared
with $m$. Thus the weight bound applies to every block in $K_T$.

For each $U_j\subseteq Z_{T'}$, conditional FKG gives
$\ip{D_j f}{a_iY_{i,k}}\ge0$ since $f,Y_{i,k}$ are increasing and
$a_i$ is fixed given the exterior of $U_j$. Thus
$\ip{K_T f}{a_iY_{i,k}}\lesssim\nobreak\ip{K_{T'}^{(n)}f}{a_iY_{i,k}}$
by the comparison of weights.

Since $P_{Z_{T'}}K_{T'}^{(n)}f=0$
and $a_i$ depends only on the exterior of $Z_{T'}$, we may subtract
$P_{Z_{T'}}Y_{i,k}$ from $Y_{i,k}$. Regrouping by $T'$ and applying
Cauchy--Schwarz gives
\begin{align*}
 \sum_{T\in\mathcal T_m}\sum_{i\in T}\ip{K_T f}{a_iY_{i,k}}
 &\lesssim \sum_{T'\in\mathcal T_n}\Big\langle K_{T'}^{(n)} f,
     \sum_{i\in T'}a_i D_{Z_{T'}}Y_{i,k}\Big\rangle\\
 &\le \Big(\sum_{T'}\sq{K_{T'}^{(n)} f}\Big)^{1/2}
     \Big(\sum_{T'}\Big\|\sum_{i\in T'}a_iD_{Z_{T'}}Y_{i,k}\Big\|_2^2\Big)^{1/2}.
\end{align*}
By Lemma~\ref{lem:local} with $\ell=n$, the first factor is
$O(n^{-1}\sqrt{T_r})$. Using only the bound $\|Y_{i,k}\|_\infty\lesssim_m k$
and the $O(n^2)$ centers per tile would give $O_m(kn)$ for the second
factor, canceling the gain of $1/n$. The next lemma uses
decay of correlations to save a power of $n$.

\begin{lemma}[Second moments of weighted sums of local functions]\label{lem:covsum}
Let $\alpha$ be as in Lemma~\ref{ratio} and $Y_{i,k}$ as in
Lemma~\ref{lem:transfer}. For $n$ sufficiently large in terms of $m$,
every integer $k\ge1$ and all $a_i\colon\Omega_{O_i}\to[0,\infty)$
satisfying $\sum_i\sq{a_i}\le1$, we have
\[
 \sum_{T'\in\mathcal T_n}\Big\|\sum_{i\in T'}a_iD_{Z_{T'}}Y_{i,k}\Big\|_2^2
 \lesssim_m k^2 n^{2-\alpha}.
\]
\end{lemma}
\begin{proof}
Fix $T'\in\mathcal T_n$, put $Z \coloneqq Z_{T'}$ and condition on the spins
outside $Z$. Under the conditional law $\mu$ on $\Omega_Z$, the $a_i$
for $i\in T'$ are fixed and $D_ZY_{i,k}=Y_{i,k}-\E_\mu Y_{i,k}$.
Expanding the square gives the quadratic form
\[
 \E_\mu\Big[\Big(\sum_{i\in T'}a_iD_ZY_{i,k}\Big)^2\Big]
 =\sum_{i,j\in T'}a_i a_j\Sigma_{ij},\qquad
 \Sigma_{ij} \coloneqq \Cov_\mu(Y_{i,k},Y_{j,k}).
\]
We claim that for every exterior configuration,
\[
 |\Sigma_{ij}|\lesssim_m k^2(1+\dist(i,j)/r)^{-\alpha}.
\]
For $\dist(i,j)<5mr$ this follows from $\|Y_{i,k}\|_\infty,
\|Y_{j,k}\|_\infty\lesssim_m k$. Otherwise the two functions depend
on spins in $\B(i,mr+1)$ and $\B(j,mr+1)$, respectively. Both balls
lie in $Z$ for large $n$, and their separation is comparable to
$\dist(i,j)$. Let $\rho$ be the product of the two marginals of $\mu$
on these balls and $\mathcal R$ the density of their joint law
relative to $\rho$. The covariance identity
$\Sigma_{ij}=\nobreak\E_\rho[(\mathcal R-\nobreak1)Y_{i,k}Y_{j,k}]$
and Lemmas~\ref{ratio} and~\ref{lem:transfer} give the claim.

For fixed $i$ and $h\ge0$, at most $O(2^{2h})$ centers $j$ satisfy
$2^h r\le\dist(i,j)<2^{h+1}r$. Summing and including the diagonal gives
\[
 \max_{i\in T'}\sum_{j\in T'}|\Sigma_{ij}|
 \lesssim_m k^2\Big(1+\sum_{h=0}^{\lceil\log_2 n\rceil}2^{(2-\alpha)h}\Big)
 \lesssim_m k^2 n^{2-\alpha}.
\]
By symmetry and $2|a_i a_j|\le a_i^2+a_j^2$, the quadratic form
is at most this maximum row sum times $\sum_{i\in T'}a_i^2$.
Averaging over the exterior spins and summing over $T'$ proves the
lemma since $\sum_i\sq{a_i}\le1$.
\end{proof}

Lemma~\ref{lem:covsum} bounds the second factor in Cauchy--Schwarz by
$O_m(k n^{1-\alpha/2})$. Together with the factor $O(n^{-1}\sqrt{T_r})$,
this bounds the double sum in \eqref{transfer} by $O_m(k n^{-\alpha/2}\sqrt{T_r})$.
If the denominator is positive, take $a_i=l_i/(\sum_j\sq{l_j})^{1/2}$.
Since $l_i\ge0$ and $\E_\pi[a_i b_i]=\E_\pi[a_i l_i]$,
we obtain in all cases
\[
 \Big(\sum_i\sq{l_i}\Big)^{1/2}
 \lesssim_m (k n^{-\alpha/2}+\rho_m^k)\sqrt{T_r}.
\]
Taking $k=\lceil\log n\rceil$ proves \eqref{first} and completes
the proof of Proposition~\ref{fine}.

\section{Averaging over parallel bands}\label{sec:grid}
We prove Proposition~\ref{coarse} for $R=Br$, $r\ge100$ and $L\ge100R$.
For each draw of the parallel bands, let $g\in L^2(\pi)$ be the
conditional mean of $u=H_R^{-1}M$ given the spins in the bands.
Let $Q$ be the operator on $L^2(\pi)$ that applies all fine block
projections once in a prescribed order. We average $Qg$ over the
bands to obtain $F\in L^2(\pi)$.

Lemma~\ref{lem:tube} controls the error in replacing $u$ by $g$.
By averaging over band translations, we bound the expected fine
energy of $Qg$ after one sweep by $O(B^{-1}T_R)$ (Lemmas~\ref{lem:edge} and~\ref{lem:sweep}).
A given block is near a band with probability $O(B^{-1})$, which
gives a second factor $B^{-1}$ in the energy of $F$.
Finally, we use the random directions of the bands to control the
energy on rare events. Given $\eta>0$, we will choose
$w>1$ and $q>0$ so that for each integer $n>2w$ and all sufficiently
large $B$, our approximation $F$ satisfies
\[
 \sum_i\sq{\one_{A_i}D_i F}\le\eta B^{-2}T_R
\]
simultaneously for every family $(A_i)_{i\in\Lambda_r}$ of events in
$\Omega$ satisfying $\pi(A_i\mid\mathcal P_i(w,n))\le q$ for all $i$.
Here we condition on the spins within distance $wr$ of $i$ and
those beyond distance $nr$.

\subsection{Conditioning on the exterior of a thin cylinder}
The regions between successive bands can wind all the way around
the torus. We compare the cost of resampling such a region with
the cost of resampling the coarse blocks that meet it.

\begin{lemma}[Variance bound in a thin cylinder]\label{lem:tube}
Fix a sufficiently small absolute $\varepsilon_0>0$. For all
sufficiently large $R$ with $L\ge100R$, let $W$ be any set of sites
in a vertical slab of width $3\varepsilon_0 R$ winding around the torus.
Then for every $v\in L^2(\pi)$,
\begin{equation}\label{tube}
 \sq{D_W v}\lesssim\sum_{k\in\Lambda_R:\,\B(k,R)\cap W\ne\varnothing}
                 \sq{D_{\B(k,R)}v}.
\end{equation}
\end{lemma}
\begin{proof}
We derive a variance inequality from \eqref{ent} and apply it twice.
The first application lets us cut the cylinder open along one row.
In the second, we use Lemma~\ref{cuts} to pin every other cut,
leaving conditionally independent slices that each fit in a single
coarse block.

Fix the exterior of $W$ and write $\mu$ for the
conditional law on $\Omega_W$. Restrict $v$ to these configurations.
For a law $\nu$ on $\Omega_W$, recall that $D$ denotes
its relative entropy with respect to $\mu$. For $S\subseteq W$,
$D(S)$ is the relative entropy of $\nu_S$ with respect to $\mu_S$,
and $h(S)=D-D(S)$. Suppose $S,T\subseteq W$ satisfy \eqref{ent}
with constant $\kappa$. For real $t$ sufficiently close to zero,
apply $h(S)+h(T)\ge\kappa D$ to the law $\nu$ with density
$d\nu/d\mu \coloneqq 1+t(v-\E_\mu v)$ and expand at $t=0$.
The coefficients of $t^2/2$ in $D$ and $D(S)$
are $\Var_\mu v$ and $\Var_\mu(\E_\mu[v\mid\rsigma_S])$, respectively.
By the law of total variance, the coefficient in $h(S)$ is
$\E_\mu[\Var_\mu(v\mid\rsigma_S)]$. Thus \eqref{ent} gives
\begin{equation}\label{varcuts}
 \kappa\Var_\mu v\le
 \E_\mu[\Var_\mu(v\mid\rsigma_S)+\Var_\mu(v\mid\rsigma_T)] .
\end{equation}
If $v$ depends only on the spins in one row, pinning that row
leaves zero conditional variance. We therefore consider two possible
cuts. Let $R_0,R_1\subseteq W$ be the rows of $W$ at heights $0$ and
$\lfloor L/2\rfloor$, respectively. Apply \eqref{varcuts} with
$S=R_0$ and $T=R_1$. Lemmas~\ref{ratio} and~\ref{lem:product} give
\eqref{ent} with a uniform constant, and $\kappa=1$ works if
either row is empty.

Consider the term for $R_b$, $b\in\{0,1\}$. Pinning just this row
of $W$ opens the slab into a rectangle (Figure~\ref{fig:cuts}(c)).
Let $\ell \coloneqq \lfloor R/10\rfloor$. For $j\ge1$ with $j\ell<L$, take as
the $j$th cut the sites of $W$ at height $b\lfloor L/2\rfloor+j\ell$
modulo $L$. The spin vectors on the cuts form a Markov chain by
separation. If two consecutive cuts are nonempty, they are at distance
at least $\ell$ and have diameters at most $3\varepsilon_0 R$.
By the decay estimate
in Lemma~\ref{ratio}, the likelihood ratio differs from one by
$O((\varepsilon_0+R^{-1})^\alpha)$ uniformly in the spins on earlier
cuts. For small enough $\varepsilon_0$ and large enough $R$, this
gives the hypothesis of Lemma~\ref{cuts}. An empty cut satisfies
the comparison trivially.

Let $J_{b,0}$ and $J_{b,1}$ be the unions of the even and odd cuts
starting from $R_b$. For each assignment on $R_b$, \eqref{alt} gives
\eqref{ent} for these unions under the conditional law with
$\kappa=1/2$. Apply \eqref{varcuts} under this law and average over
$\rsigma_{R_b}$ under $\mu$ to obtain
\[
 \E_\mu[\Var_\mu(v\mid\rsigma_{R_b})]
 \le 2\sum_{a=0}^1\E_\mu[\Var_\mu(v\mid\rsigma_{R_b\cup J_{b,a}})] .
\]
In the term indexed by $a$, the spins on $R_b\cup J_{b,a}$ are
pinned. The original row $R_b$ remains at both ends, so all intervals,
including the last, have height at most $2\ell$.
The spins in distinct intervals are conditionally independent. Group
all remaining sites in one interval into a single \emph{slice}
$A\subseteq W$, even if disconnected. By variance tensorization, the
conditional variance is at most the sum over slices of the expected
variance of $v$ with all spins outside $A$ fixed.

Average over the spins on $R_b\cup J_{b,a}$ and then over the
exterior of $W$ under $\pi$. The contribution of a slice $A$ is now
$\E_\pi[\Var_\pi(v\mid\rsigma_{A^c})]=\sq{D_A v}$.
Choose a center in $\Lambda_R$ nearest the midpoint of
the rectangle cut out by the slab and the interval. Its distance from
the midpoint is at most $1.15R/2=0.575R$ by the grid spacing. Its
block contains $A$ since the rectangle has height at most $R/5$ and
width at most $3\varepsilon_0R$. Enlarge each nonempty slice to this
block. For each of the two initial rows and each parity of the cuts,
the regular spacing assigns only $O(1)$ slices to any block. This
proves \eqref{tube}.
\end{proof}

\subsection{Random bands}
We approximate $u$ by its conditional mean $g$ given the spins in
narrow bands winding vertically around the torus. We divide the bands
into two alternating families (Figure~\ref{fig:bands}). For every draw,
the spins in either family alone suffice to predict $u$ with mean
squared error $O(T_R)$. In the next subsection we pin the spins in
one family and slide the other horizontally. The bound for the fixed
family controls how much $g$ changes on average when we resample
the spins near the moving bands.

At a fine block centered at $i$, the gradient $D_iF$ is the average
of $D_iQg$ over the choice of bands. Squaring this average to bound
the energy on rare events pairs two independent draws at the same
spin configuration. We randomize the common shape of the bands in
each draw so that the tangents from the two draws are unlikely to be
nearly parallel at the height of $i$.

With $\varepsilon_0$ from Lemma~\ref{lem:tube}, define the
\emph{band spacing} by
\[
 d \coloneqq \frac{L}{2\lceil L/(2\varepsilon_0 R)\rceil}.
\]
The rounding gives an even number $L/d$ of bands, so the families
alternate around the torus. We have $d\asymp R$ for fixed
$\varepsilon_0$, and $d\le\varepsilon_0R$ keeps the cylinders between
successive bands of either family thin enough for Lemma~\ref{lem:tube}.

Independently of the spins, sample $\Gamma \coloneqq (\xi_0,\xi_1,\zeta,\gamma)$
with four independent uniform coordinates in $[-1/200,1/200]$.
For $a=0,1$ let $S_a\subseteq\mathbb T_L$
consist of the sites within horizontal distance two of the graphs
given in coordinates $x,y\in\mathbb R/L\mathbb Z$ by
\[
 x=(2k+a)d+d\big(\xi_a+\zeta\cos(2\pi y/d)+\gamma\sin(2\pi y/d)\big),
 \qquad k=0,\ldots,L/(2d)-1 .
\]
The shift $d\xi_a$ moves all the bands of $S_a$ together, independently
of the shift of the other family. The common wave has period $d$,
so the graphs close up on the torus. Displacements from $(2k+a)d$,
slopes $dx/dy$ and second derivatives are below $d/50$, $1/10$ and
$1/d$ in absolute value, respectively. No lattice edge crosses a
graph without meeting its band.

At any fixed height the slope has a uniformly bounded density, since
at least one of the coefficients of $\zeta$ and $\gamma$ in $dx/dy$
has absolute value at least $2\pi/\sqrt2$. For $0<\theta<1/10$, call
two tangents \emph{nearly parallel} if the absolute sine of the angle
between them is below $\theta$. Since the slopes are bounded, the
tangents from two independent draws at a given height are nearly
parallel with probability $O(\theta)$.

Set $w \coloneqq 1000/\theta$ and take an integer $n>2w$. Choose $B$
sufficiently large in terms of $n$ so that Lemma~\ref{lem:tube} applies
and $d\ge100(n+20)^2r$. Suppose a band from each draw passes within
$10r$ of $i$. We compare the tangents to their graphs at the height
of $i$. The lower bound on $d$ keeps all other bands out of $\B(i,nr)$.
The second derivative bound limits the horizontal deviation of each
graph from its tangent there to $(nr)^2/(2d)<r$. Unless the tangents are
nearly parallel, our choice of $w$ thus ensures that the two bands
are well separated in $\B(i,nr)\setminus\B(i,wr)$. We choose $\theta$
in terms of $\eta$ at the end of the proof.

We now prove the prediction error bound for a single family.
Fix $\Gamma$. Given the spins on $S_a$, the spin configurations in
distinct intervening cylinders are independent. Applying variance
tensorization and averaging over $\rsigma_{S_a}$ under $\pi$ gives
\[
 \sq{D_{S_a^c}u}\le\sum_W\sq{D_Wu},
\]
where $W$ ranges over these cylinders. Each fits in a vertical
slab of width $3d\le3\varepsilon_0R$, and a coarse block meets only
$O(R/d)=O(1)$ cylinders. Summing Lemma~\ref{lem:tube} over $W$
therefore bounds $\sq{D_{S_a^c}u}$ by a constant times $\En_R(u)$.
Set $S \coloneqq S_0\cup S_1$ and $g \coloneqq P_{S^c}u$. Then
$g(\sigma)=\E_\pi[u(\rsigma)\mid\rsigma_S=\sigma_S]$
depends only on the spins of $\sigma$ in $S$.
Conditioning on both families of bands can only reduce the mean
squared error in estimating $u$, so for every draw of the bands,
\begin{equation}\label{erase}
 \sq{u-g}\le\sq{D_{S_a^c}u}\lesssim \En_R(u)=T_R\qquad(a=0,1).
\end{equation}

\begin{figure}[htbp]
\centering
\IsingMovingBands
\caption{In (a) all bands are translates of the same curve, shown
with $\xi_0=\xi_1=0$. With the spins on $S_0$ pinned, all bands of
$S_1$ move together in steps of $8r$. Panel (b) shows three consecutive
positions of one such band and its $2r$-neighborhood at position $j$.
The wave amplitude, widths and shifts are exaggerated.}
\label{fig:bands}
\end{figure}

\subsection{Moving alternate bands}
For $a\in\{0,1\}$ let $\mathcal N_a\subseteq\mathbb T_L$ be the
$2r$-neighborhood of $S_a$.
It contains every fine block that meets $S_a$. We first bound the
effect of resampling this entire neighborhood.

With the spins on $S_{1-a}$ pinned, we slide $S_a$ through $\asymp B$
positions spaced $8r$ apart (Figure~\ref{fig:bands}(b)). We predict
$g$ at each position from the pinned spins and the spins at the next
position, all of which lie outside the current neighborhood. At the
last position we use only the pinned spins. The key is to bound
the sum of the mean squared prediction
errors independently of the number of positions. Averaging over
positions then gives a factor of $B^{-1}$.

\begin{lemma}[Prediction along a Markov chain]\label{lem:prediction}
Let $X_1,\ldots,X_k$ be a Markov chain and let $h$ be a mean-zero,
square-integrable real random variable on the same probability space.
Append a constant $X_{k+1}$ and set
\[
 p_j\coloneqq\E[h\mid X_j]\quad(1\le j\le k+1),\qquad
 t_j\coloneqq\E[p_j\mid X_{j+1}]\quad(1\le j\le k).
\]
Here $p_{k+1}=t_k=0$. The mean squared prediction errors satisfy
\[
 \sum_{j=1}^k\sq{p_j-t_j}\le4\sq h .
\]
\end{lemma}
\begin{proof}
By the Markov property,
$\E[p_j\mid X_{j+1},\ldots,X_{k+1}]=\E[p_j\mid X_{j+1}]=t_j$.
Hence $p_j-t_j$ is orthogonal to every later error, since those
errors are functions of $X_{j+1},\ldots,X_{k+1}$. The sum in the
lemma is therefore the squared norm of $e\coloneqq\sum_{j=1}^k(p_j-t_j)$.

To obtain a telescoping sum, take the inner product of $e$ with $h$.
We have $\ip h{p_j}=\sq{p_j}$. The same observation $X_{j+1}$ gives
two predictions, $p_{j+1}$ for $h$ and $t_j$ for $p_j$. In particular,
$\ip h{t_j}=\ip{p_{j+1}}{t_j}$, so
\begin{align*}
 2\ip h{p_j-t_j}
 &=2\sq{p_j}-2\ip{p_{j+1}}{t_j}\\
 &\ge 2\sq{p_j}-\sq{p_{j+1}}-\sq{t_j}\\
 &=\sq{p_j}-\sq{p_{j+1}}+\sq{p_j-t_j},
\end{align*}
where the last equality uses $p_j-t_j\perp t_j$.
Summing over $j$ cancels all but $\sq{p_1}$ in the differences of
squared norms. By Cauchy--Schwarz,
\[
 \sq e=\sum_{j=1}^k\sq{p_j-t_j}
 \le 2\ip h e-\sq{p_1}\le 2\|h\|_2\|e\|_2 .
\]
This gives $\sq e\le4\sq h$.
\end{proof}

We apply the lemma to the spin vectors on the moving bands.
\begin{lemma}[Averaging over band translations]\label{lem:edge}
Let $g=P_{S^c}u$ for the random bands $S=S_0\cup S_1$.
For each $a\in\{0,1\}$, averaging over the band parameters $\Gamma$ gives
\begin{equation}\label{edge}
 \E_\Gamma\sq{D_{\mathcal N_a}g}\lesssim B^{-1}T_R .
\end{equation}
\end{lemma}
\begin{proof}
Fix $\xi_{1-a},\zeta,\gamma$ and pin the spins on $S_{1-a}$.
Let $\mu$ be the conditional law on $\Omega_{S_{1-a}^c}$ and set
$h\coloneqq u-\E_\mu u$. Until we average over the pinned spins,
we restrict functions to this space and take norms in $L^2(\mu)$.

The displacement $x\coloneqq d\xi_a$ is uniform on
$I\coloneqq[-d/200,d/200]$. For $0\le z<8r$, take the positions
\[
 x_j(z)\coloneqq\inf I+z+(j-1)8r,\qquad 1\le j\le k(z),
\]
where $k(z)$ is the largest $j$ for which $x_j(z)\in I$.
Fix $z$ and write $k=k(z)$. At position $j$ denote $S_a$, $\mathcal N_a$ and $g$ by
$S_a^{(j)}$, $\mathcal N_{a,j}$ and $g^{(j)}$, respectively.

In each cylinder between pinned bands, every path from an earlier
position to a later one crosses every intervening band. By the
spatial Markov property the spin vectors
$X_j\coloneqq\rsigma_{S_a^{(j)}}$ therefore form a Markov chain under
$\mu$. With $p_j,t_j$ as in Lemma~\ref{lem:prediction}, we have
\[
 g^{(j)}=\E_\mu[u\mid X_j]=\E_\mu u+p_j .
\]
We predict $g^{(j)}$ by $\E_\mu u+t_j$. This uses the pinned spins
and, for $j<k$, the vector $X_{j+1}$. All these spins lie outside
$\mathcal N_{a,j}$. Indeed, the pinned bands are at distance
$\asymp d$ from the moving bands. If two sites at consecutive positions
were within distance $2r$, the slope and width bounds would give
$8r\le 2r+(1/10)2r+4$, a contradiction.

The conditional mean given all spins outside $\mathcal N_{a,j}$
predicts $g^{(j)}$ with mean squared error at most $\sq{p_j-t_j}$.
Summing over the positions and using
Lemma~\ref{lem:prediction} gives
\[
 \sum_{j=1}^k\sq{D_{\mathcal N_{a,j}}g^{(j)}}
 \le\sum_{j=1}^k\sq{p_j-t_j}\le4\sq h .
\]
Let $J(x)\coloneqq\sq{D_{\mathcal N_a}g}$ at displacement $x$.
As $z$ varies over $[0,8r)$, the positions $x_j(z)$ cover $I$
exactly once. Since $|I|=d/100$ and $r/d\asymp B^{-1}$,
\[
 \E_{\xi_a}J(d\xi_a)
 =\frac1{|I|}\int_0^{8r}\sum_{j=1}^{k(z)}J(x_j(z))\,dz
 \le\frac{32r}{|I|}\sq h\lesssim B^{-1}\sq h .
\]
Averaging over the pinned spins restores the $L^2(\pi)$ norms.
In particular, since $\E_\mu u=P_{S_{1-a}^c}u$, the average of
$\sq h$ is $\sq{D_{S_{1-a}^c}u}\lesssim T_R$ by \eqref{erase}.
Averaging over $\xi_{1-a},\zeta,\gamma$ now proves \eqref{edge}.
\end{proof}

\subsection{A sweep of fine updates}
Lemma~\ref{lem:edge} controls the effect of updating all of $\mathcal N_a$
at once. Applying it separately to each fine block meeting $S_a$
would count the same neighborhood many times. We therefore approximate
$g$ by the function $Qg$ obtained by applying each fine block projection
once. Our goal is to bound both $\sq{Qg-g}$ and $\En_r(Qg)$ by a
constant times $\sum_{a=0}^1\sq{D_{\mathcal N_a}g}$. Each update erases
its own block gradient, and only nearby updates can restore it.

Color the fine blocks $U_i=\B(i,r)$ with four colors according to the pair of
parities of their grid indices. Distinct centers of the same color
are at least $2.1r$ apart, also across the periodic boundary since
$N_r$ is even. Their blocks are disjoint and nonadjacent. Fix an order
of the blocks within each color. Number the colors in the order
in which we apply their projections to the function $g$.
The heat-bath projections of color $j$ commute, so their
product $P^{(j)}$ on $L^2(\pi)$ resamples the union of these blocks
regardless of the order within the color. Define the sweep operator
$Q$ on $L^2(\pi)$ and the successive functions $h_0,\ldots,h_4\in L^2(\pi)$ by
\[
 Q \coloneqq P^{(4)}\cdots P^{(1)},\qquad h_0 \coloneqq g,\qquad h_j \coloneqq P^{(j)}h_{j-1}.
\]

\begin{lemma}[Energy after one sweep]\label{lem:sweep}
Let $g=P_{S^c}u$ and $Q=P^{(4)}\cdots P^{(1)}$.
For each $i\in\Lambda_r$, let $v_i \coloneqq D_iQg\in L^2(\pi)$ be the block
gradient after the sweep and $s_i \coloneqq \|v_i\|_2$ its norm.
Then $\En_r(Qg)=\sum_i s_i^2$, and averaging over $\Gamma$ gives
\begin{equation}\label{sweep}
 \E_\Gamma\Big[\sq{Qg-g}+\sum_i s_i^2\Big]\lesssim B^{-1}T_R .
\end{equation}
\end{lemma}
\begin{proof}
Fix the bands. We first bound how much the sweep changes $g$.
Let $\mathcal N \coloneqq \mathcal N_0\cup \mathcal N_1$ and $b \coloneqq \|D_{\mathcal N} g\|_2$.
On the original function $g$, each color satisfies $\|P^{(j)}g-g\|_2\le b$. Indeed, blocks
missing $S$ fix $g$ and we may apply them first within the color.
The remaining blocks of that color have union contained in $\mathcal N$.
For the intermediate functions, contractivity and the triangle
inequality give
\[
 \|h_j-g\|_2\le\|h_{j-1}-g\|_2+b\le jb,\qquad
 \|h_j-h_{j-1}\|_2\le(2j-1)b.
\]

For $k\in\Lambda_r$, let $\varphi_k\in L^2(\pi)$ be the function
just before the update at $k$ in the sweep. Write
$\Delta_k\coloneqq\|P_{U_k}\varphi_k-\varphi_k\|_2$ for the size of
that update. We will bound the gradients after the sweep by the
changes during the sweep, proving
\[
 \sum_i s_i^2\lesssim\sum_k\Delta_k^2\lesssim b^2 .
\]
The first inequality uses locality. We start with the second, which
follows from orthogonality. Applying the Pythagorean identity to each
update of color $j$ and then to the projection for the entire color gives
\[
 \sum_{k\text{ of color }j}\Delta_k^2
 =\sq{h_{j-1}}-\sq{h_j}=\sq{h_j-h_{j-1}} .
\]
Thus $\sum_k\Delta_k^2\lesssim b^2$.

For the first inequality, fix $i$. Just after the update at $i$ the
gradient there vanishes. A later update at $k$ with $\dist(U_i,U_k)>1$
commutes with $D_i$ and cannot increase the gradient norm.
If $\dist(U_i,U_k)\le1$, the increase is at most $\Delta_k$ by the
triangle inequality and contractivity of $D_i$. Indeed,
\[
 \|D_iP_{U_k}\varphi_k\|_2
 \le \|D_i\varphi_k\|_2+\|D_i(P_{U_k}\varphi_k-\varphi_k)\|_2
 \le \|D_i\varphi_k\|_2+\Delta_k .
\]
Summing the possible increases after the update at $i$ gives
\[
 s_i\le\sum_{\substack{k\text{ updated after }i\\
             \dist(U_i,U_k)\le1}}\Delta_k,\qquad
 \sum_i s_i^2\lesssim\sum_k\Delta_k^2 .
\]
Each block meets or is adjacent to only $O(1)$ others, so each sum
over $k$ has bounded length and each $k$ appears in $O(1)$ sums.
Since $\mathcal N_0,\mathcal N_1$ are disjoint and nonadjacent, the
commuting projections give $b^2\le\sq{D_{\mathcal N_0}g}+\sq{D_{\mathcal N_1}g}$.
Since $Qg=h_4$, both $\sq{Qg-g}$ and $\sum_i s_i^2$ are bounded
by a constant times $b^2$. Averaging over $\Gamma$ and applying
Lemma~\ref{lem:edge} to both neighborhoods proves \eqref{sweep}.
\end{proof}

\subsection{Averaging the gradients}
To complete the proof of Proposition~\ref{coarse}, we average $Qg$
over the bands, defining $F\in L^2(\pi)$ by
$F(\sigma) \coloneqq \E_\Gamma[(Qg)(\sigma)]$.

\subsubsection*{Approximation and fine energy}
By Jensen's inequality, \eqref{erase} and the first term in
Lemma~\ref{lem:sweep} give $\|F-u\|_2\lesssim\sqrt{T_R}$.

Recall that $v_i=D_iQg$ and $s_i=\|v_i\|_2$.
The sites on which $g$ depends lie in $S$. A color can enlarge this
set by at most $2r+1$ in maximum distance, since only blocks meeting
the current set can add dependencies, and these extend at most to
their external vertex boundaries. After four colors, $U_i$ can meet
this set only if $\dist(i,S)\le 4(2r+1)+r\le10r$. Hence $v_i=0$ unless
\[
 \mathcal H_i \coloneqq \{\dist(i,S)\le10r\}.
\]
We call $\mathcal H_i$ a \emph{hit}. It depends only on $\Gamma$.
The unperturbed positions $(2k+a)d$ are spaced $d$ apart. Since
the displacement is less than $d/50$ and $10r+2<d/4$, at most one
graph can give a hit, even before the shifts are chosen.
Fix $\zeta,\gamma$. On a hit, the horizontal distance from $i$ to
this graph at the height of $i$ is at most $10r+2+(1/10)10r$ by
the band width and slope bound. This restricts $d\xi_a$ to an
interval of length $O(r)$, so the conditional hit probability is
$O(r/d)=O(B^{-1})$ uniformly in $\zeta,\gamma$.
Since $v_i$ vanishes outside $\mathcal H_i$, we have
\[
 D_iF=\E_\Gamma v_i=\E_\Gamma[\one_{\mathcal H_i}v_i].
\]
Applying Cauchy--Schwarz in $\Gamma$ gains a factor of $B^{-1}$
from the hit probability in addition to the one in \eqref{sweep}.
Thus
\[
 \En_r(F)=\sum_i\sq{\E_\Gamma v_i}
 \le\sum_i\Pr_\Gamma(\mathcal H_i)\E_\Gamma s_i^2\lesssim B^{-2}T_R .
\]

\subsubsection*{Two independent draws of the bands}
Fix any family of events $(A_i)_{i\in\Lambda_r}$ as in
Proposition~\ref{coarse}, so $\pi(A_i\mid\mathcal P_i(w,n))\le q$
for every $i$.
To bound the energy of $F$ on these events, draw an independent copy
$\widetilde\Gamma$ of $\Gamma$ and use tildes for the corresponding
quantities. Squaring $D_iF(\sigma)=\E_\Gamma v_i(\sigma)$ with the
same spin configuration $\sigma$ in both factors and integrating
over $A_i$ gives
\[
 \sq{\one_{A_i}D_i F}
 =\E_{\Gamma,\widetilde\Gamma}\E_\pi
      [\one_{A_i}v_i\widetilde v_i] .
\]
Only pairs of hits contribute. For nearly parallel bands we use the
small probability of drawing such a pair. For the other pairs, once
we pin the spins outside the annulus $\B(i,nr)\setminus\B(i,wr)$,
the two gradients depend on well-separated sets of spins inside it.
Lemma~\ref{strips} will then let us exploit the small conditional
probability of $A_i$.

On a pair of hits, lift the neighborhood of $i$ to the plane.
For each draw take the tangent to the unique nearby graph at the
height of $i$, and let $\beta_i$ be the angle between these tangents
(Figure~\ref{fig:directions}(a)). We first bound the probability that
the second draw hits and the tangents are nearly parallel.
For every fixed $\Gamma$ with a hit,
\begin{equation}\label{angle}
 \Pr_{\widetilde\Gamma}(\widetilde{\mathcal H}_i,\
          |\sin\beta_i|<\theta\mid\Gamma)\lesssim\theta/B .
\end{equation}
To see this, first sample only $\widetilde\zeta,\widetilde\gamma$.
At the height of $i$ all the new graphs have the same slope,
independent of their horizontal shifts. One coefficient in this
linear combination of $\widetilde\zeta,\widetilde\gamma$ has absolute
value at least $2\pi/\sqrt2$, so the slope has a uniformly bounded
density. Both slopes lie in $[-1/10,1/10]$, so the slopes making an
angle with absolute sine below $\theta$ form an interval of length
$O(\theta)$. The probability of this angle restriction is therefore
$O(\theta)$. For every realization of the two wave coefficients,
the remaining shifts give a hit with probability $O(B^{-1})$ by
the conditional bound above. This proves \eqref{angle}.

Now suppose both draws hit and $|\sin\beta_i|\ge\theta$.
By the slope bound, each tangent passes within Euclidean distance
$15r$ of $i$. Inside $\B(i,nr)$, all sites on which $v_i$ depends
are within Euclidean distance $30r$ of the tangent for $\Gamma$.
Indeed, the four colors and $D_i$ together enlarge the dependence
set by at most $5(2r+1)$ in maximum distance. Only the nearby band
of this draw meets the enlarged neighborhood of $\B(i,nr)$ because
$d\ge100(n+20)^2r$. Converting distances and adding the band width
and Taylor error gives the bound
\[
 \sqrt2\,5(2r+1)+2+\frac{(n+20)^2r^2}{2d}\le30r .
\]
The same bound holds for the sites on which $\widetilde v_i$ depends,
using the tangent for $\widetilde\Gamma$.
Let $S'$ and $T'$ be the sets of sites in the annulus
$\B(i,nr)\setminus\B(i,wr)$ within Euclidean
distance $30r$ of the tangents for $\Gamma$ and $\widetilde\Gamma$,
respectively (Figure~\ref{fig:directions}(b)).

\begin{figure}[htbp]
\centering
\IsingDirections
\caption{Two independent draws of the bands. In (a) the dashed tangents
touch the curves at the height of $i$. In (b) their $30r$-neighborhoods
restricted to the square annulus give the sets $S',T'$ to which we apply
Lemma~\ref{strips}. The angle and widths are exaggerated.}
\label{fig:directions}
\end{figure}

Let $\nu,\widetilde\nu$ be unit normals to the tangents for
$\Gamma,\widetilde\Gamma$, respectively. For $x\in S'$ and $y\in T'$,
the distances of each site and of $i$ to the corresponding tangent give
\[
 |\nu\cdot(x-i)|,\ |\widetilde\nu\cdot(y-i)|\le 30r+15r=45r .
\]
Since the Euclidean distance between $x$ and $y$ is at most
$\sqrt2\dist(x,y)$, we get
$|\widetilde\nu\cdot(x-i)|\le45r+\sqrt2\dist(x,y)$.
The $2\times2$ matrix with rows
$\nu^\top,\widetilde\nu^\top$ has entries of absolute value at most
one and determinant of absolute value $|\sin\beta_i|\ge\theta$.
Each entry of its inverse therefore has absolute value at most
$1/\theta$. Applying the inverse to the two projections of $x-i$ gives
\[
 \theta\dist(i,x)\le90r+\sqrt2\dist(x,y).
\]
Since $w=1000/\theta$, we have $90r\le0.09\theta\dist(i,x)$.
Thus $S'$ and $T'$ satisfy the separation condition of
Lemma~\ref{strips} with $b=\theta/4$.

\subsubsection*{Energy on rare events}
We now bound $\E_\pi[\one_{A_i}|v_i\widetilde v_i|]$ for a fixed
pair of hits. Suppose first that $|\sin\beta_i|\ge\theta$.
Let $\mu$ be the law $\pi$ conditional on
$\mathcal P_i(w,n)$, so the spins off the annulus are pinned.
By assumption, $\mu(A_i)\le q$.
We can now view $v_i$ and $\widetilde v_i$ as real-valued functions
on $\Omega_{S'}$ and $\Omega_{T'}$, respectively.
Let $p=p(\theta)<2$ be the exponent in Lemma~\ref{strips}.
We apply H\"older's inequality with conjugate exponents $2/(2-p)$
and $2/p$, then apply \eqref{lp} to $U=|v_i|^{2/p}$ and
$V=|\widetilde v_i|^{2/p}$. This gives
\begin{align*}
 \E_\mu[\one_{A_i}|v_i\widetilde v_i|]
 &\le q^{1-p/2}
  \big(\E_\mu[|v_i|^{2/p}|\widetilde v_i|^{2/p}]\big)^{p/2}\\
 &\le q^{1-p/2}\|v_i\|_{2,\mu}\|\widetilde v_i\|_{2,\mu}.
\end{align*}
The strict inequality $p<2$ gives a positive power of $q$.
With Cauchy--Schwarz in place of \eqref{lp}, we would have $p=2$
and lose this gain. Integrating over the pinned spins and applying
Cauchy--Schwarz gives the bound $q^{1-p/2}s_i\widetilde s_i$.
For $|\sin\beta_i|<\theta$ we use Cauchy--Schwarz alone to obtain
$s_i\widetilde s_i$.

Let $E_{<}$ be the event that both draws hit and
$|\sin\beta_i|<\theta$, and $E_{\ge}$ the event that both hit and
$|\sin\beta_i|\ge\theta$. Each event is invariant under exchanging
$\Gamma$ and $\widetilde\Gamma$. Thus for each $E\in\{E_{<},E_{\ge}\}$ we have
$\E_{\Gamma,\widetilde\Gamma}[\one_E s_i\widetilde s_i]
\le\E_{\Gamma,\widetilde\Gamma}[\one_E s_i^2]$
by $2s_i\widetilde s_i\le s_i^2+\widetilde s_i^2$.
Since $s_i$ depends only on $\Gamma$, averaging first over
$\widetilde\Gamma$ gives
\[
 \sq{\one_{A_i}D_i F}\le
 \E_\Gamma\!\left[s_i^2\left\{
 \Pr_{\widetilde\Gamma}(E_{<}\mid\Gamma)
 +q^{1-p/2}\Pr_{\widetilde\Gamma}(E_{\ge}\mid\Gamma)
 \right\}\right].
\]
If $\Gamma$ misses, both probabilities vanish. Otherwise
\eqref{angle} bounds the first by $O(\theta/B)$, and the second is at
most $\Pr_{\widetilde\Gamma}(\widetilde{\mathcal H}_i)=O(B^{-1})$.
It follows that
\[
 \sq{\one_{A_i}D_i F}\lesssim
 B^{-1}(\theta+q^{1-p/2})\,\E_\Gamma s_i^2 .
\]
Summing and using \eqref{sweep} yields
\[
 \sum_i\sq{\one_{A_i}D_i F}
 \lesssim(\theta+q^{1-p/2}) B^{-2} T_R .
\]
The implicit constant is absolute. Choose $\theta$ small in terms of
$\eta$, fixing $w,p$, and then choose $q>0$ small enough for this $p$.
For each $n>2w$ take $B$ large enough for the geometric conditions
above. This proves Proposition~\ref{coarse}.

\section*{Statement on AI use}
The proof was obtained by Astra 6.3. AI tools also helped simplify
and check the proof, review the literature, and draft, edit and
typeset the manuscript.

\end{document}